\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[hyphens]{url}

\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{coldink}{HTML}{1F5AA6}
\definecolor{coldfill}{HTML}{DCEAF7}
\definecolor{hotink}{HTML}{9E2424}
\definecolor{hotfill}{HTML}{F8E4E2}
\definecolor{accentred}{HTML}{C02828}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Thermal Collapse of Continuous Zero-Temperature\\[0.14em]
  Optical Conductivity in Two Dimensions}
\newcommand{\pdfpapertitle}{Thermal Collapse of Continuous Zero-Temperature Optical Conductivity in Two Dimensions}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Thermal collapse of continuous zero-temperature optical conductivity, isolation no-go theorem for conserved static variables, and noncommuting limits in two-dimensional lattice systems},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{optthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{optrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{optthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{optrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.34\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{6.0mm}%
    \setlength{\rightmargin}{6.0mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.02}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.24\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.2pt}{16.4pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
One might expect a clean two-dimensional quantum lattice model whose zero-temperature optical conductivity stays continuous and strictly positive down to zero frequency to retain a well-behaved DC conductivity at arbitrarily low positive temperature. We prove that this intuition can fail completely: turning on any nonzero temperature can collapse the entire low-frequency continuum into a purely atomic optical measure with a dense set of absorption lines, destroying the real-axis DC limit and making the limits of cooling (\(T \to 0\)) and shrinking the frequency window \((0,\Omega]\) (\(\Omega \downarrow 0\)) fail to commute for the window-averaged conductivity. First, we prove a general no-go theorem in the full Gibbs trace for finite-state planar lattice models with conserved static local variables (under uniform locality bounds): whenever every finite open rectangle with any prescribed internal configuration of the static variables can be isolated from its exterior by fixing a finite pattern that works at every translated position and for every exterior configuration (via a phase-independent unitary for arbitrary site-dependent Peierls phases), thermal fluctuations populate such isolated regions at positive density, so every optically active finite-rectangle transition frequency survives as a positive point mass in every weak bulk accumulation point of the area-normalized optical measures on growing open squares at any fixed inverse temperature \(\beta = 1/T > 0\), with support equal to the closure of those positive frequencies. Hence either there is a gap above zero or point masses accumulate at zero with divergent Lorentzian absorption, ruling out any finite positive real-axis DC limit (requiring a finite zero-width limit at every sufficiently small frequency \(\omega > 0\)). Second, to show that this collapse occurs even when zero-temperature absorption is continuous down to zero frequency, we construct a fixed finite-range grand-canonical Hamiltonian on \(L \times L\) square tori (\(L \ge 3\)) at unit spin coupling and chemical potential \(1/2 < \mu < 2/3\), built from independent perpendicular charged-dimer spin chains and a separate diagonal vertex sector, with zero finite-torus static twist stiffness at every \(T > 0\). For each fixed \(\mu\) and every fixed \(\beta > 0\), thermally excited defects fragment the rows into finite segments with frozen boundary fields (with uncut rings contributing vanishing weight in the thermodynamic limit), collapsing every weak bulk accumulation point \(\nu_\beta\) onto a single common countable set of point masses \(C_\mu \subset (0,\infty)\) whose intersection with \((0,1)\) is dense, with zero Drude weight, infrared mass \(\nu_\beta((0,\Omega]) = o_\beta(\Omega^2)\), and Lebesgue-almost-everywhere zero real-axis limit; no finite real-axis DC limit exists, and sending \(\Omega \downarrow 0\) before \(T \to 0\) yields \(0\). Yet as \(T \to 0\) and \(L \to \infty\) at arbitrary relative rates, the defect density vanishes and the finite-volume optical measures converge weakly to the limiting optical measure of four critical Majorana chains in their product vacuum, yielding a unique \(\mu\)-independent zero-temperature optical measure (also reached by cooling any selection \(\beta \mapsto \nu_\beta\)) with zero Drude weight and a continuous, strictly positive density on \((0,1)\) whose exact zero-frequency right limit is given by the Barnes \(G\)-function as \(\sigma_0 = \frac{\pi}{2}[G(1/2)G(3/2)]^4 > 0\). Thus both zero-temperature DC limits equal \(\sigma_0\), whereas for every selection of positive-temperature bulk limits the frequency-window average \(\nu_\beta((0,\Omega])/\Omega\) approaches \(\sigma_0\) when \(T \to 0\) precedes \(\Omega \downarrow 0\) and \(0\) in the reverse order. All fifteen formal statements are proved in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The electrical conductivity of a quantum many-body lattice system is defined through linear response by a sequence of limiting operations: thermodynamic volume \(V \to \infty\), Lorentzian broadening \(\eta \downarrow 0\) onto the real frequency axis, frequency \(\omega \downarrow 0\) (or frequency window \(\Omega \downarrow 0\)), and temperature \(T = \beta^{-1} \downarrow 0\)~\cite{kubo1957,kohn1964}. It is well known that the distinction between static superfluid stiffness \(\Upsilon\) and dynamical charge stiffness (Drude weight \(D\)) reflects the noncommuting order of the long-wavelength (\(q \to 0\)) and zero-frequency (\(\omega \to 0\)) limits of the current response~\cite{swz1993}, while boundary conditions and the thermodynamic limit introduce further subtleties when extracting the Drude weight from finite lattices~\cite{rigol2008}. In two-dimensional quantum-critical transport, Damle and Sachdev~\cite{damle1997} highlighted that the collision-dominated (\(\omega/T \to 0\)) and collisionless (\(\omega/T \to \infty\)) limits probe distinct physical regimes, and related subtleties recur across discussions of two-dimensional anomalous metals~\cite{kapitulnik2019}. Here we ask a sharper microscopic question: when a clean two-dimensional quantum lattice Hamiltonian exhibits a continuous, strictly positive low-frequency optical conductivity down to \(\omega \downarrow 0\) at zero temperature, must its finite-temperature real-axis DC conductivity approach the same value as \(T \downarrow 0\), or even exist along the real frequency axis?

In this paper we show rigorously that this expectation fails, and we pinpoint both the general finite-temperature obstruction behind the failure and a concrete microscopic two-dimensional periodic Hamiltonian where zero-temperature optical absorption is continuous and strictly positive down to zero frequency while every positive temperature collapses onto dense singular point spectra. Throughout, we set the lattice spacing, elementary charge, \(\hbar\), and Boltzmann constant to one, and work exclusively in the unprojected grand-canonical Gibbs trace at inverse temperature \(\beta = 1/T > 0\) without post-selecting a symmetry or label sector, without quenched disorder, and without external heat baths.

\subsection{Competing optical limits}\label{subsec:intro-limits}

In finite volume \(V\) with grand-canonical Hamiltonian \(K = H - \mu N\), eigenvalues \(E_i\), partition function \(Z = \sum_i \ee^{-\beta E_i}\), and uniform current operator \(J\) along the measured axis, the area-normalized real-part optical conductivity is encoded by a finite Borel half-measure \(\nu\) on \(\R\) carrying zero mass on \((-\infty, 0)\), the positive-frequency conductivity weight \(\lambda = \nu\vert_{(0,\infty)}\) on \((0,\infty)\), and half of any delta atom at zero frequency (rigorous formulations of AC conductivity as spectral measures have also been developed for interacting fermions in disordered media~\cite{bru2015}). Reflection across zero recovers the symmetric two-sided optical measure, and the Drude weight, positive-frequency window average, and Lorentzian-broadened absorption at frequency \(\omega \in \R\) and width \(\eta > 0\) are
\begin{equation}\label{eq:intro-obs}
  D(\nu) = \frac{2}{\pi}\nu(\{0\}), \qquad
  b_\nu(\Omega) = \frac{\nu((0,\Omega])}{\Omega}, \qquad
  A_\nu(\omega,\eta) = \int_{\R} \bigl[P_\eta(\omega - x) + P_\eta(\omega + x)\bigr]\,d\nu(x),
\end{equation}
where \(P_\eta(x) = \eta / [\pi(x^2 + \eta^2)]\) is the Poisson kernel. Note that the half-open interval \((0,\Omega]\) excludes zero frequency, so \(b_\nu(\Omega)\) probes inelastic low-frequency weight separately from the Drude atom \(D(\nu)\).

We say that \(\nu\) admits a \emph{finite real-axis boundary value} \(v \in \R\) at frequency \(\omega\) if \(\lim_{\eta \downarrow 0} A_\nu(\omega,\eta) = v\). We say that \(\nu\) admits a \emph{finite real-axis DC limit} \(v \in \R\) if there exists a function \(f : \R \to \R\) and \(\delta > 0\) such that \(\lim_{\eta \downarrow 0} A_\nu(\omega,\eta) = f(\omega)\) holds at \emph{every} \(\omega \in (0,\delta)\) and \(\lim_{\omega \downarrow 0} f(\omega) = v\). Requiring a finite limit everywhere on \((0,\delta)\) is strictly stronger than extracting a right limit from a Lebesgue almost-everywhere equivalence class: modifying a density on a null set leaves weak integrals unchanged, whereas Poisson boundary values select a unique representative at every point of continuity and diverge to \(+\infty\) at every atom of \(\nu\).

Let \(\nu_{\beta,V}\) denote the finite-volume area-normalized optical half-measure at fixed \(\beta > 0\), and let \(\nu_\beta\) denote an arbitrary weak accumulation point as \(V \to \infty\) (allowing non-uniqueness of the fixed-temperature thermodynamic limit by permitting an independent selection \(\beta \mapsto \nu_\beta\)). When all such selections converge weakly as \(\beta \to \infty\) to a single cold limit \(\nu_{\mathrm{cold}}\), four natural operational limits compete:
\begin{align}
  \mathrm{(I)} &\quad \lim_{\Omega \downarrow 0} \lim_{\beta \to \infty} b_{\nu_\beta}(\Omega)
    \qquad\text{(alongside the zero-temperature window limit } \lim_{\Omega \downarrow 0} b_{\nu_{\mathrm{cold}}}(\Omega)\text{)}, \label{eq:order-I}\\
  \mathrm{(II)} &\quad \lim_{\omega \downarrow 0} \lim_{\eta \downarrow 0} A_{\nu_{\mathrm{cold}}}(\omega,\eta), \label{eq:order-II}\\
  \mathrm{(III)} &\quad \lim_{\beta \to \infty} \lim_{\omega \downarrow 0} \lim_{\eta \downarrow 0} A_{\nu_\beta}(\omega,\eta), \label{eq:order-III}\\
  \mathrm{(IV)} &\quad \lim_{\beta \to \infty} \lim_{\Omega \downarrow 0} b_{\nu_\beta}(\Omega). \label{eq:order-IV}
\end{align}
Weak convergence \(\nu_\beta \to \nu_{\mathrm{cold}}\) alone does not force \(\lim_{\beta \to \infty} b_{\nu_\beta}(\Omega) = b_{\nu_{\mathrm{cold}}}(\Omega)\) (for example, \(\nu_\beta = \delta_{1/\beta} \to \delta_0\) gives \(b_{\nu_\beta}(\Omega) \to \Omega^{-1}\) while \(b_{\nu_{\mathrm{cold}}}(\Omega) = 0\)); equality holds whenever \(\nu_{\mathrm{cold}}(\{0\}) = \nu_{\mathrm{cold}}(\{\Omega\}) = 0\), which we prove for every \(\Omega \in (0,1)\) in the dimer model (Theorems~\ref{thm:cold-density} and~\ref{thm:M-counterexample}). In order~\eqref{eq:order-III}, we even allow the inner real-axis DC limit to exist only for sufficiently large \(\beta\) along some selection of weak bulk accumulation points; refuting~\eqref{eq:order-III} for every selection automatically refutes the stricter version in which the finite-temperature volume limit \(\lim_{V\to\infty}\nu_{\beta,V}\) is also required to exist. Table~\ref{tab:orders} summarizes the sharp contrast established in this paper for our periodic two-dimensional dimer model.

\begin{table}[htbp]
\centering\footnotesize
\caption{Comparison of the four optical limit orders in the periodic two-dimensional dimer Hamiltonian~\eqref{eq:M-H} for every chemical potential \(\mu \in (1/2, 2/3)\) and every selection \(\beta \mapsto \nu_\beta\) of fixed-temperature weak bulk accumulation points, with \(\sigma_0 = \frac{\pi}{2}[G(1/2)G(3/2)]^4 > 0\).}
\label{tab:orders}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
Order & Operational prescription & Outcome in the dimer model \\
\midrule
(I) & Cool first (\(\beta \to \infty\)), then shrink frequency window (\(\Omega \downarrow 0\)) & Converges to \(\sigma_0 > 0\) \\
(II) & Cool first (\(\beta \to \infty\)), take \(\eta \downarrow 0\) at each \(\omega \in (0,1)\), then \(\omega \downarrow 0\) & Boundary \(g(\omega)\) on \((0,1)\); right limit \(\sigma_0 > 0\) \\
(III) & Take \(\eta \downarrow 0\) then \(\omega \downarrow 0\) at fixed \(\beta > 0\), then cool & Inner real-axis DC fails at every \(\beta > 0\) and every \(\nu_\beta\) \\
(IV) & Shrink frequency window (\(\Omega \downarrow 0\)) at fixed \(\beta > 0\), then cool & Converges to \(0\) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (8.55,5.85);

  \path[fill=coldfill]
    (1.15,0.95) --
    (1.15,2.55) .. controls (3.20,2.56) and (6.00,2.59) .. (8.55,2.63) --
    (8.55,0.95) -- cycle;

  \draw[coldink,line width=1.45pt]
    (1.15,2.55) .. controls (3.20,2.56) and (6.00,2.59) .. (8.55,2.63);

  \foreach \px/\ph in {
    1.50/1.12, 1.82/1.18, 2.14/1.15, 2.46/1.24, 2.78/1.20,
    3.10/1.31, 3.42/1.26, 3.74/1.40, 4.06/1.34, 4.38/1.50,
    4.72/1.88, 5.08/2.32, 5.44/2.05, 5.80/2.78, 6.16/2.42,
    6.52/3.12, 6.92/2.82, 7.32/3.52, 7.74/3.18, 8.16/3.86} {
    \draw[accentred,line width=0.72pt,->] (\px,0.95) -- (\px,\ph);
    \fill[accentred] (\px,0.95) circle (0.95pt);
  }

  \draw[hotink,densely dashed,line width=1.10pt]
    (1.15,0.95) .. controls (2.85,0.95) and (4.25,1.06) .. (5.80,1.96);

  \node[anchor=south west,font=\scriptsize,text=coldink] at (1.30,3.24)
    {\(g(0+) = \sigma_0 = \frac{\pi}{2}[G(\tfrac{1}{2})G(\tfrac{3}{2})]^4\)};
  \draw[coldink!75,line width=0.55pt,->] (1.68,3.26) -- (1.22,2.63);

  \node[anchor=west,font=\scriptsize,text=hotink] at (1.68,2.04)
    {\(b_{\nu_\beta}(\Omega) = o_\beta(\Omega)\)};
  \draw[hotink!80,line width=0.55pt,->] (3.34,1.90) -- (3.90,1.16);

  \draw[coldink,line width=1.45pt] (1.92,5.38) -- (2.42,5.38);
  \fill[coldink] (2.17,5.38) circle (1.7pt);
  \node[anchor=west,font=\scriptsize] at (2.50,5.38)
    {Cold limit \(\nu_{\mathrm{cold}}\): continuous \(g(\omega) > 0\)};

  \draw[accentred,line width=0.85pt,->] (2.17,4.76) -- (2.17,5.08);
  \fill[accentred] (2.17,4.76) circle (1.05pt);
  \node[anchor=west,font=\scriptsize] at (2.50,4.92)
    {Fixed \(\beta > 0\): dense \(C_\mu \cap (0,1)\), a.e.\ \(0\)};

  \draw[hotink,densely dashed,line width=1.05pt] (1.92,4.46) -- (2.42,4.46);
  \node[anchor=west,font=\scriptsize] at (2.50,4.46)
    {Fixed \(\beta > 0\) window avg.\ \(b_{\nu_\beta}(\Omega) = o_\beta(\Omega)\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.24,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (8.55,5.85);
\fill[coldink] (1.15,2.55) circle (2.2pt);
\draw[coldink,fill=white,line width=0.9pt] (1.15,0.95) circle (2.2pt);
\draw[coldink,fill=white,line width=0.9pt] (8.55,2.63) circle (2.0pt);

\foreach \tx/\tl in {1.15/0, 3.00/0.25, 4.85/0.5, 6.70/0.75, 8.55/1} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\tl\)};
}
\foreach \tx in {2.075, 3.925, 5.775, 7.625} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.78);
}
\node[font=\footnotesize] at (4.85,0.22) {Frequency \(\omega\) or window width \(\Omega\) (units \(J = 1\))};

\foreach \ty in {0.95, 2.55, 4.20, 5.85} {
  \draw[black,line width=0.6pt] (1.15,\ty) -- (1.28,\ty);
  \draw[black,line width=0.6pt] (8.55,\ty) -- (8.42,\ty);
}
\foreach \ty in {1.75, 3.375, 5.025} {
  \draw[black,line width=0.45pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.45pt] (8.55,\ty) -- (8.48,\ty);
}
\node[left=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize,text=coldink] at (1.15,2.55) {\(\sigma_0\)};
\node[rotate=90,font=\footnotesize] at (0.34,3.40) {Optical conductivity (schematic)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.82,5.86) {(b)};

\begin{scope}[shift={(9.85,3.34)}]
  \draw[subgray!65,line width=0.55pt] (0,0) rectangle (4.30,1.95);
  \foreach \ox in {0.28, 2.28} {
    \fill[hotfill] (\ox,0.22) rectangle (\ox+1.70,1.72);
    \draw[hotink,densely dashed,line width=0.75pt] (\ox,0.22) rectangle (\ox+1.70,1.72);
    \fill[coldfill] (\ox+0.36,0.54) rectangle (\ox+1.34,1.40);
    \draw[coldink,line width=0.9pt] (\ox+0.36,0.54) rectangle (\ox+1.34,1.40);
  }
  \node[font=\scriptsize,text=coldink] at (1.13,0.97) {\(B,\tau\)};
  \node[font=\scriptsize,text=coldink] at (3.13,0.97) {\(B,\tau\)};
  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=hotink] at (1.13,0.36) {pattern \(w\)};
  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=hotink] at (3.13,0.36) {pattern \(w\)};
  \node[anchor=south,font=\scriptsize\bfseries,text=subgray] at (2.15,2.04)
    {Locally isolated regions (Sec.~\ref{sec:islands})};
\end{scope}

\begin{scope}[shift={(9.85,0.98)}]
  \draw[subgray!65,line width=0.7pt] (0.05,0.92) -- (4.25,0.92);
  \draw[subgray!65,densely dotted,line width=0.7pt] (-0.18,0.92) -- (0.05,0.92);
  \draw[subgray!65,densely dotted,line width=0.7pt] (4.25,0.92) -- (4.48,0.92);

  \fill[coldfill!80] (0.88,0.62) rectangle (3.32,1.22);

  \fill[accentred] (0.45,0.82) rectangle (0.65,1.02);
  \fill[accentred] (3.55,0.82) rectangle (3.75,1.02);

  \foreach \gx in {1.32, 2.10, 2.88} {
    \draw[coldink,fill=white,line width=1.0pt] (\gx,0.92) circle (3.2pt);
  }
  \draw[subgray,fill=white,line width=0.75pt] (0.08,0.92) circle (2.6pt);
  \draw[subgray,fill=white,line width=0.75pt] (4.18,0.92) circle (2.6pt);

  \draw[accentred,->,line width=0.8pt] (0.68,1.10) -- (1.16,1.10);
  \draw[accentred,->,line width=0.8pt] (3.52,1.10) -- (3.04,1.10);

  \node[anchor=south,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=hotink] at (0.55,1.14)
    {cut \(a\)};
  \node[anchor=south,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=hotink] at (3.65,1.14)
    {cut \(b\)};
  \node[anchor=north,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=coldink] at (2.10,0.56)
    {active segment (\(\ell\) good edges, \(k=1\))};
  \node[anchor=north,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=subgray] at (2.10,0.16)
    {frozen neutral spins act as end fields};
  \node[anchor=south,font=\scriptsize\bfseries,text=subgray] at (2.15,1.52)
    {Periodic dimer row cutting (Sec.~\ref{sec:thermal})};
\end{scope}
\end{tikzpicture}
\caption{Physical structure of the two main results. (a) Schematic low-frequency optical conductivity of the periodic two-dimensional dimer model on \((0,1)\) (\(\sigma_0 \approx 0.272\); curve profile, window average, and pole heights are schematic). The joint cooling limit \(\nu_{\mathrm{cold}}\) has vanishing Drude weight (open circle at the origin) and a strictly positive continuous density \(g(\omega)\) on \((0,1)\) (solid blue curve, drawn nearly flat to reflect~\eqref{eq:g-formula}, with an open circle at \(\omega = 1\) indicating that the low-frequency measure identity governs \((-\infty,1)\)) with right limit \(g(0+) = \sigma_0 = \frac{\pi}{2}[G(1/2)G(3/2)]^4\). By contrast, at every fixed \(\beta > 0\), every bulk accumulation point collapses onto the common countable set \(C_\mu \subset (0,\infty)\) whose atoms in \((0,1)\) are dense (red vertical arrows, where \(A_{\nu_\beta}(x,\eta)\to+\infty\)), with Lebesgue-almost-everywhere zero boundary value and a frequency-window average \(b_{\nu_\beta}(\Omega) = \nu_\beta((0,\Omega])/\Omega = o_\beta(\Omega)\) vanishing with zero initial slope at \(\Omega = 0\) (dashed dark-red curve, reflecting \(\nu_\beta((0,\Omega]) = o_\beta(\Omega^2)\)). (b) Top: disjoint translated isolating patterns \(w\) isolating copies of a finite rectangle \((B,\tau)\) for arbitrary site-dependent Peierls phases in the isolation no-go theorem (Section~\ref{sec:islands}). Bottom: periodic row of the dimer model broken by thermally excited bad edges (\(k \in \{0,2\}\), red squares) into finite good segments (\(k = 1\), blue circles) whose endpoints experience frozen neutral-spin boundary fields \(a, b\) (Section~\ref{sec:thermal}).}
\label{fig:overview}
\end{figure}

\subsection{Overview of the main results}\label{subsec:intro-summary}

Our results split into two complementary pillars (illustrated in Figure~\ref{fig:overview}):
\begin{enumerate}
  \item \emph{Isolation no-go theorem for conserved static labels (Section~\ref{sec:islands}).} Consider a planar family of finite-range lattice Hamiltonians with a finite nonempty static label alphabet \(A\) and a fixed finite nonempty local quantum basis \(Q\) per cell, summed over all label configurations in the full grand-canonical Gibbs trace. Assume uniform locality bounds (total number of charge-transfer terms at most \(r\abs{S}\), operator norms, charge displacements, degree of the graph of potentially noncommuting terms, and label-site degree) together with a translated single-patch isolation property: for every finite open rectangle \(B\) and internal label pattern \(\tau\), fixing a finite square pattern \(w\) containing a translated copy of \(B\) factors the \emph{entire} site-dependent Peierls family at every translate inside any larger open square under a field-independent unitary identification, for every exterior label completion. At every fixed \(\beta > 0\), the area-normalized open-square optical half-measures admit weak accumulation points, and every weak bulk accumulation point \(\mu\) satisfies
  \begin{equation}\label{eq:intro-island}
    \mu(\{x\}) > 0 \quad (x \in S_\beta), \qquad
    \supp(\mu) \cap (0,\infty) = \overline{S_\beta} \cap (0,\infty),
  \end{equation}
  where \(S_\beta\) is the set of strictly positive transition energies occurring with nonzero current matrix element in some finite open rectangle and label block. Consequently, either \((0,\delta)\) carries zero mass for some \(\delta > 0\) (in which case the real-axis boundary value vanishes identically on \((0,\delta)\)) or positive atoms accumulate at zero (so \(A_\mu(\omega,\eta) \to +\infty\) arbitrarily close to zero). In both cases, no finite strictly positive real-axis DC conductivity can exist.
  \item \emph{Periodic microscopic counterexample and noncommuting limits (Sections~\ref{sec:thermal}--\ref{sec:density}).} We construct a single fixed finite-range periodic Hamiltonian \(K_\mu(\theta)\) on \(L \times L\) square tori (\(L = n + 3 \ge 3\)) built from two perpendicular families of independent nearest-neighbor edge chains alongside a separate diagonal vertex sector, at spin coupling \(J = 1\), chemical potential \(1/2 < \mu < 2/3\), and no extra hopping. Each positively oriented edge carries two hard-core charged endpoint orbitals and three neutral spins (\(32\) states per edge), coupled to nearest-neighbor edges along its row or column. Good edges (single occupancy \(k = 1\)) carry four active transverse spin flips, while bad edges (\(k \in \{0,2\}\)) freeze all flips and leave frozen neutral spins that act as boundary fields on adjacent active segments. Because of these frozen boundary fields, Theorem~\ref{thm:islands} does not apply directly; instead we prove exact periodic row cutting directly in Section~\ref{sec:thermal}. All static Peierls phases are pure gauge, so at every positive temperature static stiffness vanishes on every finite torus (\(\Upsilon = 0\)). At every fixed \(\beta > 0\), every bulk accumulation point has \(D = 0\), finite inverse-square moment, infrared mass \(\nu_\beta((0,\Omega]) = o_\beta(\Omega^2)\), Lebesgue-almost-everywhere zero boundary value, and pure-point concentration on a single countable set \(C_\mu \subset (0,\infty)\) independent of \(\beta\) and of the chosen accumulation point. In contrast, as \((\beta, L) \to (\infty,\infty)\) jointly with arbitrary relative rates, the finite-volume measures converge weakly to a unique \(\mu\)-independent cold half-measure \(\nu_{\mathrm{cold}}\) (Section~\ref{sec:cooling}), to which every fixed-temperature selection \(\nu_\beta\) also converges on cooling. Matching all even moments to the limiting optical moments in the product vacuum of four critical Majorana chains and combining exact finite Cauchy determinants, canonical Barnes products (Section~\ref{sec:determinant}), and the rescaled shape limit of weighted four-color strict partitions (Section~\ref{sec:density}) shows that \(\nu_{\mathrm{cold}}\vert_{(-\infty,1)} = g(\omega)\mathbf{1}_{(0,1)}(\omega)\,d\omega\) with strictly positive continuous \(g\) on \(\R\), \(D(\nu_{\mathrm{cold}}) = 0\), and
  \begin{equation}\label{eq:intro-sigma0}
    g(0) = \sigma_0 = \frac{\pi}{2}\bigl[G(1/2)G(3/2)\bigr]^4 > 0.
  \end{equation}
  Both zero-temperature limits~\eqref{eq:order-I} and~\eqref{eq:order-II} equal \(\sigma_0\). Open-set lower semicontinuity under cooling then forces \(C_\mu\) to meet every open subinterval of \((0,1)\), which refutes~\eqref{eq:order-III} at every positive temperature while~\eqref{eq:order-IV} yields \(0\), proving strict noncommutativity of the \(T \to 0\) and \(\Omega \downarrow 0\) limits of \(b_{\nu_\beta}(\Omega)\).
\end{enumerate}

The physical mechanism behind this stark separation is transparent: at every fixed positive temperature \(\beta > 0\), thermally excited bad edges occur at positive density, so good-run probabilities satisfy an exponential upper bound \(q(\beta)^m\) and the contribution of uncut periodic rows vanishes in the thermodynamic limit; every finite segment with fixed endpoint spins contributes a positive-density family of sharp atomic lines, and its inverse-square optical moment grows at most quadratically in length. Upon cooling, the probability of finding an entire defect-free row of diverging length \(L\) can still vanish, yet the \emph{density} of defects and fermionic excitations vanishes as \(\beta, L \to \infty\). Spatial averages of local nested commutators therefore converge to the translation-invariant critical Majorana vacuum, whose form factors assemble a continuous, strictly positive density down to zero frequency.

All fifteen formal targets corresponding to the theorems, propositions, and lemma in Sections~\ref{sec:islands}--\ref{sec:density} have been formally verified from first principles in Lean~4.36.0 and Mathlib~v4.36.0~\cite{lean4,mathlib} using only Lean's three standard axioms, with dual-kernel confirmation by both Lean's default kernel and an independent external verifier. The standalone Apache-2.0 formalization is publicly available at \url{https://github.com/takkyu2/bm-thermal-limits-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25695975}. To keep the mathematical exposition self-contained and standard, Sections~\ref{sec:intro}--\ref{sec:discussion} use standard mathematical-physics notation exclusively; Appendix~\ref{app:verification} provides the complete concordance of all fifteen verified targets, the module architecture, and the verification record.

\subsection{Finite-volume Lehmann representation}\label{subsec:intro-lehmann}

For a finite nonempty index set \(\iota\), real energy eigenvalues \(E : \iota \to \R\), complex matrix \(J \in \C^{\iota \times \iota}\), inverse temperature \(\beta > 0\), and test function \(f : \R \to \R\), define the single-transition Lehmann weight (for \(a < b\)), partition function, unnormalized response, and normalized response by
\begin{align}
  w_\beta(a,b;j) &= \pi\,\frac{\ee^{-\beta a} - \ee^{-\beta b}}{b - a}\,\abs{j}^2 \quad (a < b), \qquad
  Z_\beta(E) = \sum_{i \in \iota} \ee^{-\beta E_i} > 0, \label{eq:lehmann-w}\\
  R_\beta(E, J; f) &= \sum_{E_j < E_i} \pi\,\frac{\ee^{-\beta E_j} - \ee^{-\beta E_i}}{E_i - E_j}\,f(E_i - E_j)\,\abs{J_{ij}}^2, \qquad
  \mathcal{R}_\beta(E, J; f) = \frac{R_\beta(E, J; f)}{Z_\beta(E)}. \label{eq:lehmann-R}
\end{align}
In finite volume \(V\), dividing the discrete positive-frequency measure \(\sum_{E_j < E_i} w_\beta(E_j, E_i; J_{ij})\,\delta_{E_i - E_j}\) by \(V Z_\beta(E)\) yields the area-normalized positive-frequency Lehmann half-measure
\begin{equation}\label{eq:finite-measure}
  \nu_{\beta,V} = \frac{\pi}{V Z_\beta(E)} \sum_{E_j < E_i}
    \frac{\ee^{-\beta E_j} - \ee^{-\beta E_i}}{E_i - E_j}\,\abs{J_{ij}}^2\,\delta_{E_i - E_j}.
\end{equation}
Because the sum runs strictly over \(E_j < E_i\), every finite-volume measure~\eqref{eq:finite-measure} places zero mass on \((-\infty, 0]\); a zero-frequency atom (Drude weight) can appear only in a thermodynamic limit from positive transition lines collapsing toward zero. When a uniform Peierls phase family is generated by a Hermitian polarization operator \(X\) via \(K(t) = \ee^{\ii t X} K \ee^{-\ii t X}\) (or more generally via local charge-transfer phases \(\sum_u \ee^{-\ii t d_u} H_u\) with \([H_u, X] = d_u H_u\), as in Sections~\ref{sec:islands} and~\ref{sec:thermal}), differentiating once and twice at \(t = 0\) gives the current \(J = -K'(0) = \ii[K, X]\) and contact operator \(B = K''(0) = [X, [K, X]]\). In the energy eigenbasis, \(J_{ij} = \ii(E_i - E_j) X_{ij}\) vanishes on every degenerate block \(E_i = E_j\), and pairing \((i,j)\) with \((j,i)\) yields the exact finite-volume \(f\)-sum rule and second-moment identity:
\begin{align}\label{eq:finite-moments}
  \nu_{\beta,V}(\R) &= \frac{\pi}{2 V Z_\beta(E)} \sum_j \ee^{-\beta E_j}\,\mathrm{Re}\,[X, [K, X]]_{jj}, \nonumber\\
  \int_{\R} \omega^2\,d\nu_{\beta,V}(\omega) &= \frac{\pi}{2 V Z_\beta(E)} \sum_j \ee^{-\beta E_j}\,\mathrm{Re}\,[J, [K, J]]_{jj}.
\end{align}
Moreover, for any such polarization-generated Peierls family, setting \(p_j = \ee^{-\beta E_j}/Z_\beta(E)\), \(\Delta = E_i - E_j > 0\), and \(u_{ij} = (p_j - p_i)\abs{J_{ij}}^2/\Delta\), the contact term \(\langle B \rangle\) cancels the \(z = 0\) pole identically, so the standard Kubo complex conductivity at \(\mathrm{Im}\,z > 0\) reads
\begin{equation}\label{eq:kubo-complex}
  \sigma_V(z) = \frac{\ii}{V z}\biggl[\langle B \rangle - \sum_{E_j < E_i} \frac{2\Delta^2 u_{ij}}{\Delta^2 - z^2}\biggr]
  = \frac{\ii}{V} \sum_{E_j < E_i} u_{ij} \biggl(\frac{1}{z - \Delta} + \frac{1}{z + \Delta}\biggr),
\end{equation}
whose real part at \(z = \omega + \ii\eta\) (\(\eta > 0\)) coincides identically with \(A_{\nu_{\beta,V}}(\omega,\eta)\) in~\eqref{eq:intro-obs} for the measure~\eqref{eq:finite-measure}. In a common energy and conserved-charge basis, a charge-conserving current connects equal-charge states, so transition gaps of \(K = H - \mu N\) and \(H\) coincide.

\section{Isolated Finite Regions in Planar Lattice Models}\label{sec:islands}

We first isolate the general finite-temperature mechanism that prevents a strictly positive real-axis DC limit whenever finite spatial patches can be decoupled from their surroundings by fixing a static conserved label pattern.

\subsection{Local Peierls families}\label{subsec:islands-setup}

For a finite site set \(S\) and finite nonempty energy-basis index set \(\iota\), a \emph{site-dependent Peierls family} consists of real zero-field energies \(E : \iota \to \R\), Hermitian matrix-valued maps \(K : (S \to \R) \to \C^{\iota \times \iota}\) with \(K(0) = \diag(E)\), and current matrices \(J : (S \to \R) \to \C^{\iota \times \iota}\) satisfying the directional derivative identity
\begin{equation}\label{eq:probe-deriv}
  \left.\frac{d}{dt}\, K(t a)_{ij}\right\vert_{t = 0} = -J(a)_{ij}
  \qquad (a : S \to \R,\ i,j \in \iota).
\end{equation}
No preferred basis is fixed inside degenerate zero-field eigenspaces. Write \(\mathcal{R}_\beta(P, a; f) = \mathcal{R}_\beta(E, J(a); f)\) for the normalized optical response of a Peierls family \(P = (E, K, J)\) along profile \(a\). Given a site embedding \(e : T \hookrightarrow S\) and a second Peierls family \(B\) on \(T\) with finite nonempty index set \(\kappa\), we say that \(P\) \emph{splits off \(B\) along \(e\)} if there exist a positive integer \(n\), an exterior Peierls family \(R\) on \(S\) with index set \(\{1,\dots,n\}\), and a field-independent unitary matrix \(U \in \C^{\iota \times (\kappa \times \{1,\dots,n\})}\) such that for every real site profile \(a : S \to \R\),
\begin{equation}\label{eq:splits}
  U^\dagger K_P(a) U = K_B(a \circ e) \otimes I_n + I_\kappa \otimes K_R\bigl(a\vert_{S \setminus e(T)}\bigr),
\end{equation}
where \(a\vert_{S \setminus e(T)}\) denotes the profile equal to \(0\) on \(e(T)\) and equal to \(a\) outside \(e(T)\). Any field-independent constant energy shift is absorbed into \(K_R\). Crucially, \(U\) does not depend on \(a\), and~\eqref{eq:splits} holds for arbitrary site-dependent profiles \(a\), allowing disjoint copies to be switched off one by one.

To formulate finite-range locality with static conserved labels in a coordinate-free way, fix a finite nonempty label alphabet \(A\), a finite nonempty site set \(S\), a finite nonempty quantum index set \(\iota\), and an integer locality bound \(r \in \Nat\). A \emph{local static-label box} of parameter \(r\) consists of a label-independent term count \(m \le r \abs{S}\), a shared symmetric neighborhood graph \(\mathcal{N}(u) \subseteq \{1,\dots,m\}\), and a shared site-incidence map \(\mathcal{T}(x) \subseteq \{1,\dots,m\}\) (encoding locality abstractly via total term count and interaction/incidence degrees rather than via an explicit Euclidean distance), together with an assignment to each label array \(\tau : S \to A\) of a Peierls family \(P_\tau\) on \((S, \iota)\), a Hermitian polarization matrix \(X_\tau\), a list of local charge-transfer terms \(H_{\tau,u} \in \C^{\iota \times \iota}\) with displacements \(d_{\tau,u} \in \R\) (\(1 \le u \le m\)), and a unitary frame \(F_\tau \in \C^{\iota \times \iota}\) mapping energy coordinates back to a common physical basis, such that:
\begin{enumerate}
  \item \emph{Charge-transfer Peierls terms:} \([H_{\tau,u}, X_\tau] = d_{\tau,u} H_{\tau,u}\) and \(K_\tau(t \mathbf{1}) = \sum_{u=1}^m \ee^{-\ii t d_{\tau,u}} H_{\tau,u}\) for all \(t \in \R\), with uniform bounds \(\norm{H_{\tau,u}} \le r\) and \(\abs{d_{\tau,u}} \le r\).
  \item \emph{Bounded interaction degree:} \(\abs{\mathcal{N}(u)} \le r\) for all \(u\), and \([H_{\tau,u}, H_{\tau,v}] = 0\) whenever \(v \notin \mathcal{N}(u)\).
  \item \emph{Local label dependence:} \(\abs{\mathcal{T}(x)} \le r\) for every site \(x \in S\), and whenever \(\tau\) and \(\sigma\) agree on all \(x\) with \(u \in \mathcal{T}(x)\), their physical-frame operators coincide: \(F_\tau H_{\tau,u} F_\tau^\dagger = F_\sigma H_{\sigma,u} F_\sigma^\dagger\).
\end{enumerate}
The full grand-canonical partition function and area-normalized optical response of such a box at inverse temperature \(\beta > 0\) sum over all label arrays without post-selection:
\begin{equation}\label{eq:box-avg}
  Z_{\mathrm{tot}}(\beta) = \sum_{\tau : S \to A} Z_\beta(E_\tau), \qquad
  \overline{\mathcal{R}}_\beta(f) = \frac{1}{\abs{S} Z_{\mathrm{tot}}(\beta)}
    \sum_{\tau : S \to A} Z_\beta(E_\tau)\,\mathcal{R}_\beta(P_\tau, \mathbf{1}; f),
\end{equation}
and the corresponding finite optical half-measure \(\nu_\beta\) assigns mass \(\overline{\mathcal{R}}_\beta(\mathbf{1}_E)\) to every Borel set \(E \subseteq \R\).

Now consider open rectangles \(d = (d_1, d_2) \in \Nat^2\) representing grids \(\Lambda_d = \{0,\dots,d_1\} \times \{0,\dots,d_2\}\) of side lengths \((d_1+1) \times (d_2+1)\). Fix a finite nonempty local quantum basis \(Q\) per cell, so the Hilbert-space index set on \(\Lambda_d\) is \(Q^{\Lambda_d}\). A \emph{planar static-label family} of parameter \(r\) assigns a local static-label box \(M_d\) on \((A, \Lambda_d, Q^{\Lambda_d})\) to every rectangle \(d \in \Nat^2\). An embedding \(e : \Lambda_a \hookrightarrow \Lambda_b\) is a \emph{translation} if \(e(i_1, i_2) = (x + i_1, y + i_2)\) for some \(x, y \in \Nat\). We impose the following \emph{local isolation hypothesis}: for every rectangle \(d\) and every internal label array \(\tau : \Lambda_d \to A\), there exist a patch index \(p \in \Nat\), a translation \(e : \Lambda_d \hookrightarrow \Lambda_{(p,p)}\), and a finite square pattern \(w : \Lambda_{(p,p)} \to A\) such that for every \(L \in \Nat\), every translation \(g : \Lambda_{(p,p)} \hookrightarrow \Lambda_{(L,L)}\), and every completion \(\sigma : \Lambda_{(L,L)} \to A\) satisfying \(\sigma \circ g = w\), the block \(M_{(L,L)}(\sigma)\) splits off \(M_d(\tau)\) along \(g \circ e\).

\subsection{Patch insertion into the full Gibbs trace}\label{subsec:islands-lemmas}

We write \(\delta_x^{\mathrm{pt}}(y) = \mathbf{1}_{\{x\}}(y)\) for the point indicator at \(x \in \R\), and define the patch cost constant
\begin{equation}\label{eq:patch-cost}
  \Gamma(A, T, r, \beta) = \abs{A}^{\abs{T}} \exp\bigl(2 \beta \abs{T} r^2\bigr).
\end{equation}

\begin{lemma}[Positivity of transition weights]\label{lem:bright}
For every \(\beta > 0\), \(a < b\), and \(j \in \C\), the Lehmann transition weight~\eqref{eq:lehmann-w} satisfies \(w_\beta(a, b; j) > 0\) if and only if \(j \ne 0\).
\end{lemma}

\begin{proof}
Since \(\beta > 0\) and \(a < b\), both \(b - a > 0\) and \(\ee^{-\beta a} - \ee^{-\beta b} > 0\), so the prefactor \(\pi(\ee^{-\beta a} - \ee^{-\beta b})/(b - a)\) is strictly positive; hence \(w_\beta(a, b; j) > 0 \iff \abs{j}^2 > 0 \iff j \ne 0\).
\end{proof}

\begin{proposition}[Finite contact sum rule]\label{prop:contact}
For any Peierls family \(P = (E, K, J)\) equipped with charge-transfer terms \((X, H_u, d_u)_{u=1}^m\) and any \(\beta \in \R\),
\begin{equation}\label{eq:contact-rule}
  J(\mathbf{1}) = \ii\bigl[\diag(E), X\bigr], \qquad
  R_\beta\bigl(E, J(\mathbf{1}); 1\bigr)
  = \frac{\pi}{2}\sum_{j \in \iota} \ee^{-\beta E_j}\,\mathrm{Re}\,\bigl[X, [\diag(E), X]\bigr]_{jj}.
\end{equation}
\end{proposition}

\begin{proof}
Setting \(t = 0\) in \(K(t\mathbf{1}) = \sum_u \ee^{-\ii t d_u} H_u\) gives \(\diag(E) = \sum_u H_u\). Differentiating entrywise at \(t = 0\) and comparing with~\eqref{eq:probe-deriv} yields
\[
  J(\mathbf{1}) = \ii \sum_{u=1}^m d_u H_u = \ii \sum_{u=1}^m [H_u, X] = \ii\bigl[\diag(E), X\bigr].
\]
Hence \(\abs{J(\mathbf{1})_{ij}}^2 = (E_i - E_j)^2 \abs{X_{ij}}^2\). On the other hand, since \(X\) is Hermitian,
\[
  \mathrm{Re}\,\bigl[X, [\diag(E), X]\bigr]_{jj} = 2 \sum_{i \in \iota} (E_i - E_j)\abs{X_{ij}}^2.
\]
Multiplying by \(\frac{\pi}{2}\ee^{-\beta E_j}\), summing over \(j\), and symmetrizing each unordered pair \((i,j)\) against \((j,i)\) reproduces precisely \(R_\beta(E, J(\mathbf{1}); 1)\), with equal-energy terms canceling identically.
\end{proof}

\begin{proposition}[Full-Gibbs patch insertion]\label{prop:patch}
Let \(M\) be a local static-label box of parameter \(r\) on \((A, S, \iota)\), let \(\beta > 0\), let \(e : T \hookrightarrow S\) be an embedding with pattern \(w : T \to A\), and let \(g : (S \to A) \to [0,\infty)\) be any nonnegative exterior weight satisfying \(g(\tau_{e \leftarrow w}) = g(\tau)\) for all \(\tau\), where \(\tau_{e \leftarrow w}\) overwrites \(\tau\) by \(w\) on \(e(T)\) and leaves \(S \setminus e(T)\) unchanged. Then
\begin{equation}\label{eq:thermal-patch}
  \sum_{\tau : S \to A} Z_\beta(E_\tau)\, g(\tau)
  \le \Gamma(A, T, r, \beta) \sum_{\substack{\tau : S \to A \\ \tau \circ e = w}} Z_\beta(E_\tau)\, g(\tau).
\end{equation}
\end{proposition}

\begin{proof}
We first establish the scalar-convexity Gibbs comparison: if two Hermitian matrices on \(\iota\) with eigenvalues \(E, D\) satisfy \(\norm{U^\dagger \diag(E) U - \diag(D)} \le c\) for a unitary overlap \(U\), then for every \(i\),
\[
  \sum_j \abs{U_{ij}}^2 D_j = \bigl(U \diag(D) U^\dagger\bigr)_{ii} \le E_i + c.
\]
Because the matrix \((\abs{U_{ij}}^2)\) is doubly stochastic and \(x \mapsto \ee^{-\beta x}\) is convex for \(\beta > 0\), Jensen's inequality gives \(\ee^{-\beta(E_i + c)} \le \sum_j \abs{U_{ij}}^2 \ee^{-\beta D_j}\); summing over \(i\) yields \(Z_\beta(E) \le \ee^{\beta c} Z_\beta(D)\).

For any \(\tau\) and \(\sigma = \tau_{e \leftarrow w}\), the arrays agree outside \(e(T)\). By the local label dependence property, at most \(\abs{T} r\) terms \(u \in \bigcup_{x \in e(T)} \mathcal{T}(x)\) can differ in physical coordinates, and each difference has norm at most \(2r\); thus the physical-frame zero-field Hamiltonians satisfy \(\norm{H_\tau^{\mathrm{phys}} - H_\sigma^{\mathrm{phys}}} \le 2\abs{T} r^2\). Conjugating by the unitary overlap \(U = F_\tau^\dagger F_\sigma\) and applying the Gibbs comparison gives \(Z_\beta(E_\tau) \le \ee^{2\beta\abs{T}r^2} Z_\beta(E_{\tau_{e \leftarrow w}})\). Finally, the map \(\tau \mapsto (\tau \circ e, \tau_{e \leftarrow w})\) is injective from \((S \to A)\) into \((T \to A) \times \{\sigma : \sigma \circ e = w\}\). Summing over \(\tau\) and using \(g(\tau) = g(\tau_{e \leftarrow w}) \ge 0\) multiplies the restricted sum by \(\abs{A}^{\abs{T}} \ee^{2\beta\abs{T}r^2} = \Gamma(A, T, r, \beta)\).
\end{proof}

Note that~\eqref{eq:thermal-patch} requires neither operator monotonicity of the exponential nor strict positivity of the exterior conditioning event; the multiplicative form remains valid even when the exterior weight vanishes identically.

\begin{proposition}[Area-normalized spectral line lower bound]\label{prop:packed}
Let \(M\) be a local static-label box of parameter \(r\) on \((A, S, \iota)\), let \(B\) be a Peierls family on \((T, \kappa)\) with \(\kappa\) finite and nonempty, and let \(I\) be a finite index set with embeddings \(e_i : T \hookrightarrow S\) and patch embeddings \(p_i : V \hookrightarrow S\) (\(i \in I\)) together with a common pattern \(w : V \to A\). Assume that the images \(e_i(T)\) are pairwise disjoint for distinct \(i \in I\), and that for every \(\tau : S \to A\) and \(i \in I\) with \(\tau \circ p_i = w\), the block \(M(\tau)\) splits off \(B\) along \(e_i\). Then for every \(\beta > 0\) and every \(x \in \R\),
\begin{equation}\label{eq:packed-line}
  \frac{\abs{I}\,\mathcal{R}_\beta(B, \mathbf{1}; \delta_x^{\mathrm{pt}})}{\abs{S}\,\Gamma(A, V, r, \beta)}
  \le \overline{\mathcal{R}}_\beta(\delta_x^{\mathrm{pt}}).
\end{equation}
\end{proposition}

\begin{proof}
Two algebraic ingredients handle arbitrary degeneracies cleanly. First, if a unitary \(U\) intertwines \(\diag(E)\) and \(\diag(D)\), then \(U_{ij} = 0\) whenever \(E_i \ne D_j\); hence Hadamard multiplication of a matrix by any function of \((E_j, E_i)\) intertwines conjugation by \(U\), and pairing with the matrix itself in the Hilbert--Schmidt inner product shows that \(R_\beta(E, J; f)\) is invariant under unitary frame changes for every test function \(f\). Second, for a tensor sum \(K_B \otimes I + I \otimes K_R\) and current \(J_B \otimes I + I \otimes J_R\), off-diagonal transitions change at most one tensor factor while the spectator factor contributes its partition function, giving exact additivity of the normalized response \(\mathcal{R}_\beta\).

Now fix a label array \(\tau\) and enumerate the active index subset \(I_\tau = \{i \in I : \tau \circ p_i = w\}\). Starting from the uniform profile \(a_0 = \mathbf{1}\), we remove the disjoint subsets \(e_i(T)\) (\(i \in I_\tau\)) one by one: at step \(i\), the current profile still equals \(1\) on \(e_i(T)\) by disjointness, so differentiating~\eqref{eq:splits} at \(a = 0\) and applying unitary frame invariance and tensor additivity splits the response into \(\mathcal{R}_\beta(B, \mathbf{1}; f)\) plus the response with \(e_i(T)\) zeroed out. Because \(f = \delta_x^{\mathrm{pt}} \ge 0\), the final remainder is nonnegative, yielding
\[
  \mathcal{R}_\beta\bigl(M(\tau), \mathbf{1}; \delta_x^{\mathrm{pt}}\bigr)
  \ge \sum_{i \in I} \mathbf{1}_{\{\tau \circ p_i = w\}}\,\mathcal{R}_\beta\bigl(B, \mathbf{1}; \delta_x^{\mathrm{pt}}\bigr).
\]
No simultaneous multi-patch factorization is ever assumed. Multiplying by \(Z_\beta(E_\tau)\), summing over \(\tau\), exchanging the sums over \(\tau\) and \(i\), and applying Proposition~\ref{prop:patch} with \(g \equiv 1\) to each \(p_i\) yields \(\sum_{\tau : \tau \circ p_i = w} Z_\beta(E_\tau) \ge Z_{\mathrm{tot}}(\beta)/\Gamma(A, V, r, \beta)\). Dividing by \(\abs{S} Z_{\mathrm{tot}}(\beta)\) gives~\eqref{eq:packed-line}.
\end{proof}

\subsection{The isolation no-go theorem}\label{subsec:islands-main}

For a planar static-label family \(M\) of parameter \(r\) and \(\beta > 0\), let \(\nu_{\beta,L}\) denote the area-normalized optical half-measure of the open square \(M_{(L,L)}\) of side \(L + 1\), and define the set of bright finite-box transition energies
\begin{equation}\label{eq:active-lines}
  S_\beta = \bigl\{x > 0 : \exists\, d \in \Nat^2,\ \exists\, \tau : \Lambda_d \to A,\ \mathcal{R}_\beta\bigl(M_d(\tau), \mathbf{1}; \delta_x^{\mathrm{pt}}\bigr) > 0\bigr\}.
\end{equation}
We say that a finite Borel measure \(\mu\) on \(\R\) is a \emph{weak bulk accumulation point} of \(\{\nu_{\beta,L}\}_{L \ge 0}\) if \(\mu\) is a cluster point in the weak topology of finite Borel measures as \(L \to \infty\).

\begin{theorem}[Optical no-go theorem for locally isolated regions]\label{thm:islands}
Let \(M\) be a planar static-label family of parameter \(r\) with finite nonempty alphabet \(A\) and finite nonempty local basis \(Q\), and fix \(\beta > 0\).
\begin{enumerate}
  \item \emph{Bulk compactness (without isolation):} The sequence \(\{\nu_{\beta,L}\}_{L \ge 0}\) admits at least one weak bulk accumulation point \(\nu\).
  \item \emph{Line survival and support equality:} Assume in addition that \(M\) satisfies the local isolation hypothesis. Then every weak bulk accumulation point \(\mu\) satisfies
  \begin{equation}\label{eq:island-support}
    \mu(\{x\}) > 0 \quad \text{for every } x \in S_\beta, \qquad
    \supp(\mu) \cap (0,\infty) = \overline{S_\beta} \cap (0,\infty).
  \end{equation}
  \item \emph{Gap-or-poles dichotomy and exclusion of positive real-axis DC:} Under the local isolation hypothesis, every weak bulk accumulation point \(\mu\) satisfies at least one of the following two alternatives:
  \begin{itemize}
    \item \emph{Open gap:} there exists \(\delta > 0\) such that \(\mu((0,\delta)) = 0\), in which case \(\lim_{\eta \downarrow 0} A_\mu(\omega,\eta) = 0\) for every \(\omega \in (0,\delta)\);
    \item \emph{Accumulating poles:} for every \(\delta > 0\) there exists \(\omega \in (0,\delta)\) with \(\mu(\{\omega\}) > 0\) and \(\lim_{\eta \downarrow 0} A_\mu(\omega,\eta) = +\infty\).
  \end{itemize}
  In particular, \(\mu\) cannot admit any finite strictly positive real-axis DC limit \(v > 0\).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (1).} In any block \(\tau\) of a local box \(M\) on \(S\), differentiating \(K_\tau(t\mathbf{1}) = \sum_u \ee^{-\ii t d_u} H_u\) twice at \(t = 0\) and using \([X_\tau, H_u] = -d_u H_u\) gives \([X_\tau, [\diag(E_\tau), X_\tau]] = K_\tau''(0) = -\sum_{u=1}^m d_u^2 H_u\), whose operator norm is at most \(m r^3 \le r^4 \abs{S}\). By Proposition~\ref{prop:contact}, the area-normalized total mass is bounded uniformly by
\[
  \nu_{\beta,L}(\R) \le \frac{\pi}{2} r^4.
\]
For the second moment, writing \(J(\mathbf{1}) = \sum_u j_u\) with \(j_u = \ii d_u H_u\) and \(\norm{j_u} \le r^2\), expanding \([J(\mathbf{1}), [\diag(E), J(\mathbf{1})]] = \sum_{u,v,w} [j_w, [H_u, j_v]]\) restricts \(v \in \mathcal{N}(u)\) (at most \(r\) choices) and \(w \in \mathcal{N}(u) \cup \mathcal{N}(v)\) (at most \(2r\) choices), because \([H_u, j_v] = 0\) outside \(\mathcal{N}(u)\) and \(j_w\) commutes with both \(H_u\) and \(j_v\) outside \(\mathcal{N}(u) \cup \mathcal{N}(v)\). Since \(\norm{[j_w, [H_u, j_v]]} \le 4 r^5\), summing over \(u \le r\abs{S}\) yields \(\norm{[J(\mathbf{1}), [\diag(E), J(\mathbf{1})]]} \le 8 r^8 \abs{S}\), and the finite second-moment identity~\eqref{eq:finite-moments} gives
\[
  \int_{\R} \omega^2\,d\nu_{\beta,L}(\omega) \le 4\pi r^8,
  \qquad
  \nu_{\beta,L}\bigl([-R, R]^c\bigr) \le \frac{4\pi r^8}{R^2} \quad (R > 0).
\]
Uniform boundedness of total mass and uniform tightness imply relative compactness in the weak topology of finite Borel measures by Prokhorov's theorem, producing a weak accumulation point.

\emph{Part (2).} Fix \(x \in S_\beta\), witnessed by a rectangle \(d\) and array \(\tau\) with \(w_0 = \mathcal{R}_\beta(M_d(\tau), \mathbf{1}; \delta_x^{\mathrm{pt}}) > 0\). Let \((p, e, w)\) be the isolating square patch of side \(p + 1\) given by the isolation hypothesis. For every \(L \ge p\), tile \(\Lambda_{(L,L)}\) with \(k^2\) disjoint translated copies of \(\Lambda_{(p,p)}\), where \(k = \lfloor (L + 1)/(p + 1) \rfloor \ge 1\). Since \(L + 1 < (k + 1)(p + 1) \le 2 k (p + 1)\), the packed area fraction obeys \(k^2 / (L + 1)^2 \ge [2(p + 1)]^{-2}\). Applying Proposition~\ref{prop:packed} yields, for all \(L \ge p\),
\begin{equation}\label{eq:island-lower}
  \nu_{\beta,L}(\{x\}) \ge \frac{w_0}{4(p + 1)^2\,\Gamma\bigl(A, \Lambda_{(p,p)}, r, \beta\bigr)} > 0.
\end{equation}
Because \(\{x\}\) is closed, the Portmanteau theorem passes~\eqref{eq:island-lower} to every weak bulk accumulation point \(\mu\), proving \(\mu(\{x\}) > 0\) and hence \(\overline{S_\beta} \subseteq \supp(\mu)\). Conversely, every transition contributing to \(\nu_{\beta,L}\) with positive weight has transition energy in \(S_\beta\), so \(\nu_{\beta,L}(U) = 0\) for every open set \(U\) disjoint from \(S_\beta\). By Portmanteau lower semicontinuity on open sets, \(\mu(U) = 0\) for every such \(U\); taking \(U = \overline{S_\beta}^c\) gives \(\supp(\mu) \subseteq \overline{S_\beta}\) (and taking \(U = (-\infty, 0)\) gives \(\mu((-\infty, 0)) = 0\)), establishing~\eqref{eq:island-support} (in fact \(\supp(\mu) = \overline{S_\beta}\)).

\emph{Part (3).} If \(\mu((0,\delta)) > 0\) fails for some \(\delta > 0\), then \(\mu((0,\delta)) = 0\) gives an open gap. For any \(\omega \in (0,\delta)\), put \(d = \min(\omega, \delta - \omega) > 0\); then \(\mu\)-almost every \(y\) satisfies \(y \ge 0\) and either \(y = 0\) or \(y \ge \delta\), so both \(\abs{\omega - y} \ge d\) and \(\abs{\omega + y} \ge d\). Since \(P_\eta(u) \le \eta / (\pi d^2)\) for \(\abs{u} \ge d\), integrating gives \(0 \le A_\mu(\omega,\eta) \le 2\mu(\R)\eta/(\pi d^2) \to 0\) as \(\eta \downarrow 0\) (a possible atom at zero does not alter this bound). Hence any real-axis DC limit must vanish, excluding \(v > 0\).

Conversely, if \(\mu((0,\delta)) > 0\) for every \(\delta > 0\), then by the open-set property proved in Part~(2) each interval \((0,\delta)\) must intersect \(S_\beta\) at some \(\omega \in (0,\delta)\), for which \(\mu(\{\omega\}) > 0\). Restricting the integral~\eqref{eq:intro-obs} to the singleton \(\{\omega\}\) yields
\begin{equation}\label{eq:atom-pole}
  A_\mu(\omega,\eta) \ge \mu(\{\omega\})\,P_\eta(0) = \frac{\mu(\{\omega\})}{\pi \eta} \xrightarrow[\eta \downarrow 0]{} +\infty.
\end{equation}
Thus no interval \((0,\delta)\) can support a finite real-axis boundary function \(f(\omega)\), ruling out every finite real-axis DC limit \(v \in \R\).
\end{proof}

\begin{remark}[Scope of Theorem~\ref{thm:islands}]\label{rem:islands-scope}
Theorem~\ref{thm:islands} leaves open whether a bulk accumulation point carries a nonzero Drude atom at zero frequency and permits a continuous spectral component supported on \(\overline{S_\beta} \cap (0,\infty)\). It requires static conserved labels and translated single-copy splitting across all site-dependent Peierls profiles; dynamical labels, exterior-modulated internal spectra, and periodic boundary conditions where boundary fields survive on cuts lie outside its hypotheses and require separate analysis, as we carry out next for a concrete periodic model.
\end{remark}

\section{Periodic Dimer Model at Positive Temperature}\label{sec:thermal}

We now construct a single fixed finite-range periodic Hamiltonian on the two-dimensional square torus, with nearest-neighbor interactions in the edge sector and an independent diagonal vertex sector, and analyze its optical spectrum at every fixed inverse temperature \(\beta > 0\). Because thermally excited defective edges leave frozen neutral spins that act as boundary fields on neighboring active segments, we prove periodic row cutting directly without invoking Theorem~\ref{thm:islands}.

\subsection{The microscopic torus Hamiltonian}\label{subsec:thermal-model}

Consider a periodic square torus \(\Lambda_L = (\Z/L\Z)^2\) of side length \(L = n + 3 \ge 3\) (\(n \in \Nat\)), with volume \(V = L^2\). Each vertex \(r \in \Lambda_L\) carries six classical diagonal variables: a charged occupation \(n_r \in \{0,\dots,15\}\) and five neutral variables \(A_r, B_r \in \{0,\dots,3\}\), \(C_{xx,r}, C_{xy,r}, C_{yy,r} \in \{-1, 0, 1\}\). Writing \((D_x f)(r) = f(r + \hat{x}) - f(r)\) and \((D_y f)(r) = f(r + \hat{y}) - f(r)\) for forward periodic lattice differences, define the diagonal vertex grand-canonical energy
\begin{equation}\label{eq:M-vertex}
  K_{\mathrm{d}}(\mu)
  = \sum_{r \in \Lambda_L} \Bigl[A_r B_r + 64\bigl(\abs{D_y A_r} + \abs{D_x B_r} + R_r^2 + \abs{Q_r}\bigr) - \mu n_r\Bigr],
\end{equation}
where \(R_r = A_r - B_r - D_x^2 C_{xx,r} - D_x D_y C_{xy,r} - D_y^2 C_{yy,r}\) and \(Q_r = n_r - A_r - B_r - A_r B_r\). Through the second differences in \(R_r^2\), \(K_{\mathrm{d}}(\mu)\) has finite range \(2\) in the maximum norm (\(\ell^\infty\)), and it enters the full torus Hamiltonian below as an independent diagonal sector commuting with all edge operators.

Each positively oriented nearest-neighbor edge \(e\) (horizontal or vertical) carries five binary degrees of freedom (\(32\) states per edge): two hard-core charged boson orbitals at its left and right endpoints, with occupations \(n_{eL}, n_{eR} \in \{0, 1\}\), and three neutral Ising spins with diagonal Pauli operators \(S_{ec} \in \{-1, +1\}\) and spin-flip operators \(T_{ec}\) (\(c = 2, 3, 4\)). Distinct edges meeting at a vertex carry distinct orbitals. Set
\begin{align}
  k_e &= n_{eL} + n_{eR}, \qquad S_{e1} = n_{eR} - n_{eL}, \qquad
  T_{e1}(\theta_e) = \ee^{\ii\theta_e} b_{eR}^\dagger b_{eL} + \ee^{-\ii\theta_e} b_{eL}^\dagger b_{eR}, \nonumber\\
  X_{e1} &= S_{e1} S_{e2} S_{e3} S_{e4}, \qquad X_{ec} = S_{ec} \quad (c = 2, 3, 4), \label{eq:M-ops}\\
  Z_{e1}(\theta_e) &= T_{e1}(\theta_e), \qquad Z_{ec}(\theta_e) = T_{e1}(\theta_e) T_{ec} \quad (c = 2, 3, 4). \nonumber
\end{align}
At unit spin coupling \(J = 1\) and chemical potential \(\mu\) in the open window
\begin{equation}\label{eq:mu-window}
  \frac{1}{2} < \mu < \frac{2}{3},
\end{equation}
the grand-canonical torus Hamiltonian with arbitrary real edge Peierls phases \(\theta = \{\theta_e\}\) is
\begin{equation}\label{eq:M-H}
  K_\mu(\theta) = K_{\mathrm{d}}(\mu)
  + \sum_{\alpha \in \{x,y\}} \sum_{e \parallel \alpha}
    \Biggl[10(k_e - 1)^2 - \mu k_e - \sum_{c=1}^4 \bigl(X_{ec} X_{e + \hat{\alpha}, c} + Z_{ec}(\theta_e)\bigr)\Biggr],
\end{equation}
with no additional hopping between distinct edges. The total conserved charge is \(N = \sum_r n_r + \sum_e k_e\), and every individual edge occupation \(k_e \in \{0, 1, 2\}\) commutes with \(K_\mu(\theta)\). The full Hilbert space has dimension \((16 \cdot 4^2 \cdot 3^3 \cdot 32^2)^{L^2}\), and the grand-canonical trace sums over all vertex states, all \(32\) states of every edge, and both coordinate axes without projection.

We parameterize the \(32\) states of a single edge by a defect flag \(a \in \{\mathrm{good}, \mathrm{bad}\}\) and four logical spins \(s = (s_1, s_2, s_3, s_4) \in \{\pm 1\}^4\), identifying each neutral Ising spin \(s_c \in \{\pm 1\}\) (\(c = 2, 3, 4\)) with a physical binary coordinate \(b_c = (1 + s_c)/2 \in \{0, 1\}\) (so \(s_c = 2b_c - 1\)). A \emph{good} edge (\(k = 1\)) is mapped to \((n_L, n_R, b_2, b_3, b_4)\) with \(n_R = (1 + \prod_{c=1}^4 s_c)/2\) and \(n_L = 1 - n_R\); a \emph{bad} edge (\(k \in \{0, 2\}\)) is mapped to \((n_R, n_R, b_2, b_3, b_4)\) with \(n_L = n_R = (1 + s_1)/2\), so \(s_1\) records whether \(k = 0\) or \(k = 2\).

\begin{theorem}[Physical edge encoding]\label{thm:M-edges}
The coordinate map from \(\{\mathrm{good}, \mathrm{bad}\} \times \{\pm 1\}^4\) to the \(32\) physical states \(\{0,1\}^5\) of an edge is a bijection. In these coordinates:
\begin{enumerate}
  \item For every \((a, s)\), the edge charge satisfies \(k(a, s) = n_L + n_R\) (equal to \(1\) on good edges and \(1 + s_1\) on bad edges), and the first-color order variable satisfies \(X_1(a, s) = (n_R - n_L) s_2 s_3 s_4\) (equal to \(s_1\) on good edges and \(0\) on bad edges), while \(X_c(a, s) = s_c\) for \(c = 2, 3, 4\).
  \item On a good edge, flipping logical spin \(s_c \mapsto -s_c\) (\(c \in \{1,2,3,4\}\)) exchanges \(n_L \leftrightarrow n_R\) while flipping neutral spin \(c\) if \(c > 1\) and leaving all other neutral spins unchanged; moreover \(n_R(\mathrm{good}, s) = (1 + \prod_{c=1}^4 s_c)/2\). On a bad edge, all four hop operators \(Z_{ec}(\theta_e)\) vanish identically.
\end{enumerate}
\end{theorem}

\begin{proof}
Direct check on the \(32\) binary states: on the \(16\) states with \(n_L + n_R = 1\), the parity product \(s_1 = (n_R - n_L) s_2 s_3 s_4 \in \{\pm 1\}\) uniquely determines \(n_R = (1 + s_1 s_2 s_3 s_4)/2\) and \(n_L = 1 - n_R\), and flipping any one \(s_c\) reverses the product \(\prod_d s_d\) and thus swaps \((n_L, n_R)\). On the \(16\) states with \(n_L = n_R \in \{0, 1\}\), \(s_1 = 2 n_R - 1\) encodes \(k = 1 + s_1 \in \{0, 2\}\), \(S_1 = n_R - n_L = 0\) annihilates \(X_1\), and the hard-core single-particle hopping operator \(T_{e1}(\theta_e)\) annihilates both the empty state \((0, 0)\) and the doubly occupied state \((1, 1)\), so every \(Z_{ec}(\theta_e)\) vanishes.
\end{proof}

Label the measured axis first (say \(\alpha = x\)). For a single row of length \(L\) with fixed cut pattern \(a : \Z/L\Z \to \{\mathrm{good}, \mathrm{bad}\}\), the row Hamiltonian on the \(16^L\)-dimensional logical spin space is
\begin{equation}\label{eq:ringH}
  H_a(\mu) = \diag\bigl(V_a(\mu)\bigr) - F_a,
\end{equation}
where \(V_a(\mu)(x) = \sum_{i \in \Z/L\Z} \bigl[v_\mu(a_i, x_i) - \sum_{c=1}^4 X_c(a_i, x_i) X_c(a_{i+1}, x_{i+1})\bigr]\) with \(v_\mu(\mathrm{good}, s) = -\mu\) and \(v_\mu(\mathrm{bad}, s) = 10 - \mu(1 + s_1)\), and \(F_a = \sum_{i : a_i = \mathrm{good}} \sum_{c=1}^4 \sigma_i^{(c)}\) sums the four logical spin flips on every good edge. With row polarization \(\Pi_a(\theta) = \diag\bigl(\sum_i \theta_i n_{R}(a_i, x_i)\bigr)\) and uniform polarization \(\Pi_a = \Pi_a(\mathbf{1})\), the Peierls-twisted row Hamiltonian is
\[
  H_a(\mu; \theta)_{xy} = \exp\bigl(\ii(\Pi_a(\theta)_x - \Pi_a(\theta)_y)\bigr)\, H_a(\mu)_{xy}.
\]
For \(\beta \ne 0\) (in particular, all physical inverse temperatures \(\beta > 0\)), the full torus static free energy per unit area for an arbitrary edge phase field \(\theta\) on both axes is
\begin{equation}\label{eq:static-free}
  f_L(\mu,\beta;\theta) = -\frac{1}{\beta L^2}\Biggl[\log Z_{\mathrm{d}}(\mu,\beta) + \sum_{\alpha \in \{x,y\}} \sum_{r=1}^L \log \sum_{a} Z_\beta\bigl(H_a(\mu;\theta_{\alpha,r})\bigr)\Biggr],
\end{equation}
and the static stiffness along \(\theta\) is \(\Upsilon_L(\mu,\beta;\theta) = \partial_t^2 f_L(\mu,\beta;t\theta)\vert_{t=0}\).

\begin{theorem}[Vanishing static stiffness]\label{thm:M-twist}
For every \(\mu \in \R\), every \(L \ge 1\), and every real phase field \(\theta\) on the \(L \times L\) torus:
\begin{enumerate}
  \item For every \(\beta > 0\) (indeed every \(\beta \ne 0\)), the static free energy density is identically independent of \(\theta\): \(f_L(\mu,\beta;\theta) = f_L(\mu,\beta;0)\), and the static stiffness vanishes identically: \(\Upsilon_L(\mu,\beta;\theta) = 0\).
  \item For every \(\beta \in \R\) and every cut sector \(a\), \(H_a(\mu)\) is Hermitian, \(Z_\beta(H_a(\mu;\xi)) = Z_\beta(H_a(\mu))\) for every row profile \(\xi \in \R^L\), and for every matrix entry \((x, y)\) the first uniform derivative \(h'_{xy}(t) = \frac{d}{dt} H_a(\mu; t\mathbf{1})_{xy}\) satisfies
  \begin{equation}\label{eq:M-derivs}
    h'_{xy}(0) = -\bigl(\ii[H_a(\mu), \Pi_a]\bigr)_{xy}, \qquad
    \left.\frac{d}{dt}\, h'_{xy}(t)\right\vert_{t=0} = \bigl[\Pi_a, [H_a(\mu), \Pi_a]\bigr]_{xy}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Set \(U_\xi = \diag(\ee^{\ii \Pi_a(\xi)_x})\). Then \(U_\xi\) is unitary and \(H_a(\mu;\xi) = U_\xi H_a(\mu) U_\xi^\dagger\) holds identically, including across the periodic seam, because each surviving flip on good edge \(i\) changes \(n_{R,i}\) by \(\pm 1\) and shifts no other edge's \(n_{R,j}\). Conjugation preserves Hermiticity and all eigenvalues, hence preserves \(Z_\beta\) in every cut sector for all \(\beta \in \R\) and makes \(f_L(\mu,\beta;\theta)\) constant in \(\theta\) for all \(\beta \ne 0\), yielding \(\Upsilon_L(\mu,\beta;\theta) = 0\). Differentiating \(H_a(\mu; t\mathbf{1})_{xy} = \ee^{-\ii t (\Pi_{a,y} - \Pi_{a,x})} H_a(\mu)_{xy}\) once and twice at \(t = 0\) gives~\eqref{eq:M-derivs}. (In the formalization of Appendix~\ref{app:verification}, totalized real division extends Part~(1) formally to \(\beta = 0\) as well, with the \(L^{-2}\) factor applied outside the second derivative of the total static free energy.)
\end{proof}

Denote by \(\nu_{\beta,L}\) the area-normalized optical half-measure~\eqref{eq:finite-measure} of the full \(L \times L\) torus Hamiltonian \(K_\mu(0)\) along the measured axis (\(L = n + 3 \ge 3\)) with uniform polarization \(\Pi = \sum_{e \parallel x} n_{eR}\) and current \(J = \ii[K_\mu(0), \Pi]\).

\begin{proposition}[One-row optical reduction]\label{prop:M-volume}
For every \(\mu \in \R\), every \(\beta > 0\), every \(L = n + 3 \ge 3\), and every Borel set \(S \subseteq \R\),
\begin{align}
  \nu_{\beta,L}(S) &= \frac{1}{L}\,\mathcal{R}_{\beta,\mathrm{row}}(L, \mu; \mathbf{1}_S), \label{eq:M-volume}\\
  \nu_{\beta,L}(S) &= \frac{\pi}{L^2 Z_{\mathrm{tor}}(\beta)}
    \sum_{E_j < E_i} \ee^{-\beta E_j}\bigl(1 - \ee^{-\beta(E_i - E_j)}\bigr)
    (E_i - E_j)\,\abs{\Pi_{ij}}^2\,\mathbf{1}_S(E_i - E_j), \label{eq:M-polar}
\end{align}
where \(\mathcal{R}_{\beta,\mathrm{row}}(L, \mu; \cdot)\) is the normalized optical response of a single periodic row summed over all \(2^L\) cut sectors \(a\), and~\eqref{eq:M-polar} runs over the full unprojected eigenbasis of the \(L \times L\) torus.
\end{proposition}

\begin{proof}
In \(K_\mu(0)\), the \(L\) measured rows, the \(L\) perpendicular rows, and the diagonal vertex sector commute and form a tensor sum of independent factors. Because \(\Pi\) acts solely on the \(L\) measured rows, the perpendicular rows and vertex degrees of freedom have zero polarization and contribute zero optical response by tensor additivity. The \(L\) measured rows are isomorphic, contributing \(L\) times the single-row response; dividing by \(V = L^2\) yields~\eqref{eq:M-volume}. Substituting \(\abs{J_{ij}}^2 = (E_i - E_j)^2\abs{\Pi_{ij}}^2\) and \(\ee^{-\beta E_j} - \ee^{-\beta E_i} = \ee^{-\beta E_j}(1 - \ee^{-\beta(E_i - E_j)})\) into~\eqref{eq:finite-measure} gives~\eqref{eq:M-polar}.
\end{proof}

\subsection{Periodic row fragmentation}\label{subsec:thermal-cuts}

To analyze the single-row trace over all \(2^L\) cut patterns \(a\) and all \(16^L\) spin configurations, we expose the frozen spins of bad edges as static labels without distorting the Gibbs weights. Adjoin an auxiliary inert four-spin coordinate \(w_i \in \{\pm 1\}^4\) to each edge \(i \in \Z/L\Z\). For each cut pattern \(a\), swap the physical spin \(x_i\) with the inert spin \(w_i\) at every bad edge \(a_i = \mathrm{bad}\). This involutive permutation commutes with every surviving flip (which acts only on good edges) and maps \(H_a(\mu)\) and \(\Pi_a\) to block-diagonal operators indexed by a 32-letter static array \(z = (a, w) : \Z/L\Z \to \{\mathrm{good}, \mathrm{bad}\} \times \{\pm 1\}^4\), where at each bad edge \(w_i\) fixes its charge and neutral spins while at each good edge \(w_i\) is unused. Both the optical numerator and the row partition function pick up the exact same redundancy factor \(16^L\), which cancels identically without any cut-dependent entropy correction.

For any two static arrays \(z, z'\) differing on a subset \(P \subseteq \Z/L\Z\) of size \(m = \abs{P}\), the single-edge diagonal term \(v_\mu - \mathrm{pair}_X\) has absolute value at most \(12 + 4 = 16\) for \(\mu \in (1/2, 2/3)\), and changing \(m\) sites alters at most \(2m\) adjacent bond terms (at most \(64 m\) in diagonal norm) and at most \(m\) transverse-field terms of norm at most \(4\) each; hence the shifted Hamiltonians obey \(\norm{H_z - H_{z'}} \le 68 m\). Repeating the scalar-convexity Gibbs comparison and injective overwrite argument of Proposition~\ref{prop:patch} with this row-specific norm bound \(68 m\) (in place of the generic box bound \(2 r^2 m\)) yields, for every \(m\)-site embedding \(e : \{0,\dots,m-1\} \hookrightarrow \Z/L\Z\), every fixed static pattern \(w\) of length \(m\), and every nonnegative exterior weight \(g\) invariant under overwriting on \(e\),
\begin{equation}\label{eq:M-pm}
\begin{gathered}
  \E_\beta\bigl[g(z)\,\mathbf{1}_{\{z \circ e = w\}}\bigr]
  \ge p_m(\beta)\,\E_\beta[g(z)], \\
  p_m(\beta) = 32^{-m} \ee^{-68 \beta m},
  \qquad
  q(\beta) = 1 - p_1(\beta) \in (0, 1).
\end{gathered}
\end{equation}
Iterating the single-site insertion of a specific bad letter on \(m\) distinct sites proves that the full-Gibbs probability of finding all \(m\) sites good is at most \(q(\beta)^m\).

Whenever a static array \(z\) has at least one bad edge, every good site belongs to a unique maximal contiguous good run \(\{i+1, \dots, i+\ell\}\) (indices modulo \(L\), \(1 \le \ell < L\)) bounded on the left by bad edge \(i\) with frozen spin \(s_L = w_i\) and on the right by bad edge \(i+\ell+1\) with frozen spin \(s_R = w_{i+\ell+1}\) (where \(i\) and \(i+\ell+1\) may coincide if \(\ell = L - 1\)). Grouping the \(\ell + 1\) bonds starting at \(i, \dots, i + \ell\) together with the on-site energy of the left cut defines a finite fragment Hamiltonian \(H_{\ell, s_L, s_R}(\mu)\) on \(\{\pm 1\}^{4\ell}\) with polarization \(\Pi_\ell = \sum_{j=1}^\ell n_{R,j}\) and unscaled optical half-measure \(\nu_{\ell, s_L, s_R}\). On colors \(c = 2, 3, 4\), the fragment experiences fixed boundary fields set by \(s_L, s_R\); on color \(c = 1\), both bad ends have \(X_1 = 0\). Removing the polarization from each maximal run one by one via tensor additivity decomposes the single-row response of every cut configuration \(z\) into the exact sum of its finite-fragment responses, while the all-good configurations contribute the uncut ring term. A related fragmentation mechanism, in which static charges partition a lattice into finite active clusters with discrete spectral responses, has been identified in disorder-free localized lattice gauge theories~\cite{chakraborty2023}; here the fragment decomposition holds exactly for the optical half-measure in the full grand-canonical Gibbs trace.

\begin{proposition}[Finite-fragment moment bounds]\label{prop:M-fragment}
For every \(L \in \Nat\), every cut pattern \(a : \{0, \dots, L - 1\} \to \{\mathrm{good}, \mathrm{bad}\}\), every diagonal potential \(V : \{\pm 1\}^{4L} \to \R\), and every \(\beta > 0\), let \(H = \diag(V) - F_a\) and let \(\nu\) be the unscaled finite optical half-measure of \((H, \Pi_a)\). Then
\begin{equation}\label{eq:M-fragment}
  \bigl[\Pi_a, [H, \Pi_a]\bigr] = F_a, \qquad
  \int_{\R} \frac{d\nu(E)}{E^2} \le \pi \beta L^2, \qquad
  \nu(\R) \le 2\pi L.
\end{equation}
For \(L = 0\) the index set is empty, \(F_a = \Pi_a = 0\), and \(\nu = 0\), so~\eqref{eq:M-fragment} holds trivially; for \(L \ge 1\), identifying \(\{0, \dots, L - 1\}\) with \(\Z/L\Z\) covers both every finite fragment \(H_{\ell, s_L, s_R}(\mu)\) of length \(\ell\) with arbitrary frozen boundary fields and an uncut periodic ring of length \(L\).
\end{proposition}

\begin{proof}
Because \(\Pi_a\) and \(\diag(V)\) are diagonal, \([\diag(V), \Pi_a] = 0\). Every matrix element of \(F_a\) comes from a single good-edge flip, which changes \(\Pi_a\) by \(\pm 1\), so \((\Pi_{a,x} - \Pi_{a,y})^2 (F_a)_{xy} = (F_a)_{xy}\); expanding \([\Pi_a, [-F_a, \Pi_a]]_{xy} = (\Pi_{a,x} - \Pi_{a,y})^2 (F_a)_{xy}\) gives \([\Pi_a, [H, \Pi_a]] = F_a\). Since \(\norm{F_a} \le 4 L\), the contact sum rule (Proposition~\ref{prop:contact}) immediately yields \(\nu(\R) \le \frac{\pi}{2}(4L) = 2\pi L\).

For the inverse-square moment, in the energy eigenbasis of \(H\) each positive transition \(E_j < E_i\) obeys
\[
  \pi\,\frac{\ee^{-\beta E_j} - \ee^{-\beta E_i}}{E_i - E_j}\,\frac{(E_i - E_j)^2}{(E_i - E_j)^2}
  = \pi\,\ee^{-\beta E_j}\,\frac{1 - \ee^{-\beta(E_i - E_j)}}{E_i - E_j}
  \le \pi \beta\,\ee^{-\beta E_j}.
\]
Summing \(\abs{(\tilde{\Pi}_a)_{ij}}^2\) over \(i\) gives the squared column norm \(\le \norm{\tilde{\Pi}_a}^2 = \norm{\Pi_a}^2 \le L^2\). Multiplying by \(\ee^{-\beta E_j}\), summing over \(j\), and dividing by \(Z_\beta(H)\) yields \(\int E^{-2}\,d\nu(E) \le \pi \beta L^2\).
\end{proof}

\subsection{Pure-point thermal optical spectra}\label{subsec:thermal-main}

Let \(C_\mu \subset (0,\infty)\) be the countable set of all strictly positive transition energies occurring with positive optical weight in at least one finite fragment \((\ell, s_L, s_R)\) (\(\ell \ge 1\), \(s_L, s_R \in \{\pm 1\}^4\)). By Lemma~\ref{lem:bright}, whether a transition energy of \((\ell, s_L, s_R)\) is bright depends solely on the nonvanishing of its matrix element, so \(C_\mu\) is independent of \(\beta > 0\).

\begin{theorem}[Positive-temperature pure-point optical spectrum]\label{thm:M-thermal}
For every chemical potential \(\mu \in (1/2, 2/3)\):
\begin{enumerate}
  \item At every fixed \(\beta > 0\), weak bulk accumulation points of \(\{\nu_{\beta,L}\}_{L \ge 3}\) exist; in particular, there exists at least one selection \(\beta \mapsto \nu_\beta\) of fixed-temperature bulk accumulation points.
  \item Every weak bulk accumulation point \(\nu\) at every fixed \(\beta > 0\) is concentrated on the same \(\beta\)-independent countable set \(C_\mu \subset (0,\infty)\) (\(\nu(C_\mu^c) = 0\)) and satisfies:
  \begin{align}
    &\nu(\{x\}) > 0 \quad\text{and}\quad \lim_{\eta \downarrow 0} A_\nu(x, \eta) = +\infty
      \qquad\text{for every } x \in C_\mu, \label{eq:hot-atoms}\\
    &D(\nu) = 0, \qquad
     \int_{\R} \frac{d\nu(E)}{E^2} < \infty, \qquad
     \lim_{\Omega \downarrow 0} \frac{\nu((0,\Omega])}{\Omega^2} = 0, \qquad
     \lim_{\Omega \downarrow 0} b_\nu(\Omega) = 0, \label{eq:hot-ir}\\
    &\lim_{\eta \downarrow 0} A_\nu(\omega, \eta) = 0
      \qquad\text{for Lebesgue-almost every } \omega \in \R. \label{eq:hot-ae}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{proof}
Fix \(\mu \in (1/2, 2/3)\) and \(\beta > 0\), and abbreviate \(q = q(\beta) \in (0, 1)\) and \(p_m = p_m(\beta) > 0\). For each fragment of length \(\ell \ge 1\), we have \(\norm{H_{\ell, s_L, s_R}} \le 16(\ell + 1) + 4\ell \le 36\ell\), so every transition gap is at most \(72\ell\); combining with Proposition~\ref{prop:M-fragment} gives the coarse bound \(\nu_{\ell, s_L, s_R}(\R) \le 72^2 \pi \beta \ell^4\) (and the same bound holds for an uncut ring of length \(L\) since \(\norm{H_z} \le 20L \le 36L\)). Define the dominating finite Borel measure
\begin{equation}\label{eq:M-cap}
  \Lambda_{\mu,\beta} = \sum_{\ell=1}^\infty q^\ell \sum_{s_L, s_R \in \{\pm 1\}^4} \nu_{\ell, s_L, s_R},
  \qquad
  r_L = 72^2 \pi \beta L^4 q^L.
\end{equation}
Because \(q < 1\) and there are \(256\) endpoint pairs \((s_L, s_R)\), both \(\Lambda_{\mu,\beta}(\R) < \infty\) and \(\int E^{-2}\,d\Lambda_{\mu,\beta}(E) \le 256 \pi \beta \sum_{\ell \ge 1} \ell^2 q^\ell < \infty\), and \(\sum_L r_L < \infty\). For any Borel set \(S\) and any \(L \ge 3\), summing the maximal-run expansion over start positions \(i \in \Z/L\Z\) (each contributing at most \(q^\ell \sum_{s_L,s_R} \nu_{\ell,s_L,s_R}(S)\) by the good-run upper bound) and dividing by \(L\) cancels the sum over \(i\), while bounding the uncut ring by \(r_L\) yields
\begin{equation}\label{eq:M-dom}
  \nu_{\beta,L}(S) \le \Lambda_{\mu,\beta}(S) + r_L.
\end{equation}
Since \(\Lambda_{\mu,\beta}\) is finite and \(r_L \to 0\), the sequence \(\{\nu_{\beta,L}\}\) is uniformly bounded and tight, so weak bulk accumulation points exist by Prokhorov's theorem. For any weak accumulation point \(\nu\) and every open set \(U\), Portmanteau lower semicontinuity and~\eqref{eq:M-dom} give \(\nu(U) \le \Lambda_{\mu,\beta}(U)\); by outer regularity of finite Borel measures on \(\R\), \(\nu \le \Lambda_{\mu,\beta}\) holds on all Borel sets.

Because \(\Lambda_{\mu,\beta}\) is a countable sum of finite point spectra supported on \(C_\mu \subset (0,\infty)\), we immediately obtain \(\nu(C_\mu^c) = 0\), \(D(\nu) = (2/\pi)\nu(\{0\}) = 0\), and \(\int E^{-2}\,d\nu(E) \le \int E^{-2}\,d\Lambda_{\mu,\beta}(E) < \infty\). Dominated convergence applied to \(\Omega^{-2}\mathbf{1}_{(0,\Omega]}(E) \le E^{-2}\) off the \(\nu\)-null singleton \(\{0\}\) proves \(\nu((0,\Omega])/\Omega^2 \to 0\), and hence \(b_\nu(\Omega) = \nu((0,\Omega])/\Omega \to 0\), establishing~\eqref{eq:hot-ir}.

Conversely, fix any \(x \in C_\mu\), witnessed by a fragment \((\ell, s_L, s_R)\) with \(\nu_{\ell, s_L, s_R}(\{x\}) > 0\). For every \(L \ge \ell + 2\) and each start site \(i \in \Z/L\Z\), specifying a bad edge with spin \(s_L\) at \(i\), \(\ell\) good edges at \(i+1,\dots,i+\ell\) together with one fixed assignment of their unused inert spins (out of the \(16^\ell\) equivalent assignments in the \(32\)-letter alphabet), and a bad edge with spin \(s_R\) at \(i+\ell+1\) defines a single static pattern of length \(\ell + 2\) whose Gibbs probability is at least \(p_{\ell+2}\) by~\eqref{eq:M-pm}. Summing over all \(L\) start sites and dividing by \(L\) gives \(\nu_{\beta,L}(\{x\}) \ge p_{\ell+2}\nu_{\ell,s_L,s_R}(\{x\}) > 0\) for all \(L \ge \ell + 2\). Closed-singleton upper semicontinuity passes this lower bound to \(\nu(\{x\}) > 0\), and~\eqref{eq:atom-pole} forces \(A_\nu(x,\eta) \to +\infty\), proving~\eqref{eq:hot-atoms}.

Finally, for~\eqref{eq:hot-ae}, set \(F_\omega(t) = \int P_t(\omega - y)\,d\nu(y)\) for \(t > 0\). Whenever \(\abs{\omega - y} > 3t\), an elementary comparison gives
\[
  P_t(\omega - y) = \frac{t}{\pi((\omega - y)^2 + t^2)}
  \le \frac{3}{4}\,\frac{2t}{\pi((\omega - y)^2 + 4t^2)} = \frac{3}{4}\,P_{2t}(\omega - y),
\]
whereas on the closed ball \(\overline{B}(\omega, 3t)\) we have \(P_t \le (\pi t)^{-1}\). Integrating over \(y\) yields the dyadic contraction inequality
\begin{equation}\label{eq:dyadic-poisson}
  0 \le F_\omega(t) \le g_\omega(t) + \frac{3}{4} F_\omega(2t), \qquad
  g_\omega(t) = \frac{\nu\bigl(\overline{B}(\omega, 3t)\bigr)}{\pi t}.
\end{equation}
Because \(\nu\) is concentrated on the countable set \(C_\mu\), it is mutually singular with respect to Lebesgue measure; by the Besicovitch--Lebesgue differentiation theorem, \(g_\omega(t) \to 0\) as \(t \downarrow 0\) for Lebesgue-almost every \(\omega\). Fix such an \(\omega\) and any \(\varepsilon > 0\). Choose \(d > 0\) so that \(g_\omega(t) < \varepsilon/8\) for all \(t \in (0, d)\), and set \(C = \max(\nu(\R)/(\pi d), \varepsilon)\). Descending inductively across dyadic shells \([2^{-n} d, d)\) via~\eqref{eq:dyadic-poisson} bounds \(F_\omega(t) \le C\) for all \(t > 0\), and iterating~\eqref{eq:dyadic-poisson} \(n\) times on \((0, 2^{-n} d)\) yields \(F_\omega(t) \le \varepsilon/2 + (3/4)^n C\), proving \(F_\omega(t) \to 0\). Since reflection \(\omega \mapsto -\omega\) preserves Lebesgue null sets, \(F_\omega(t) + F_{-\omega}(t) = A_\nu(\omega, t) \to 0\) holds simultaneously for Lebesgue-almost every \(\omega \in \R\).
\end{proof}

\section{Joint Cooling Limit via Critical Majorana Chains}\label{sec:cooling}

At fixed positive temperature, long good segments are exponentially suppressed by \(q(\beta)^\ell\), an estimate that degenerates as \(\beta \to \infty\). To control the cooling limit without assuming either uniqueness of fixed-temperature bulk limits or a positive probability of defect-free rows, we instead control the \emph{density} of bad edges and fermionic excitations in the full row Gibbs trace, and prove convergence of all even optical moments to those of four critical Majorana chains in a product vacuum.

\subsection{Variational defect density bound}\label{subsec:cooling-defects}

Work in the single-row representation~\eqref{eq:ringH} on the \(16^L\)-dimensional logical spin space, summed over all \(2^L\) cut patterns \(a\). Denote by \(H_\varnothing(\mu)\) the all-good row Hamiltonian (\(a \equiv \mathrm{good}\)) and by \(\abs{a} = \#\{i : a_i = \mathrm{bad}\}\) the number of bad edges. For every \(\mu \in (1/2, 2/3)\), flipping a good edge to a bad edge raises the on-site potential \(v_\mu\) by at least \(10 - \mu \cdot 2 - (-\mu) = 10 - \mu > 9\) (when \(s_1 = +1\), and by \(10 + \mu > 9\) when \(s_1 = -1\)), alters at most two first-color Ising bonds \(X_{i1} X_{i+1,1}\) by at most \(1\) each (hence raises the pair potential by at least \(-2\abs{a}\) summed around the ring), and removes the four spin-flip operators on each bad edge (norm cost at most \(4\abs{a}\)). Consequently, for every state (normalized positive semidefinite expectation functional) \(\rho\) on \(\C^{16^L}\),
\begin{equation}\label{eq:defect-cost}
  \rho\bigl(H_a(\mu)\bigr) \ge \rho\bigl(H_\varnothing(\mu)\bigr) + 3\abs{a}.
\end{equation}

Let \(\E_{\mu,\beta,L}\) denote the full row Gibbs average over pairs \((a, \rho)\) where \(\rho\) is an eigenstate of \(H_a(\mu)\) weighted by \(\ee^{-\beta E} / Z_{\mathrm{row}}(\beta)\). Since the total dimension of the row Hilbert space over all \(2^L\) cut sectors is \(2^L \cdot 16^L = 32^L\), Jensen's inequality for \(\exp\) yields \(\exp\bigl(\beta \E_{\mu,\beta,L}[\rho(H_a)]\bigr) \le 32^L / Z_{\mathrm{row}}(\beta)\). Bounding \(Z_{\mathrm{row}}(\beta)\) below by a single Boltzmann weight \(\ee^{-\beta E_i}\) of \(H_\varnothing(\mu)\) and taking convex combinations in the energy eigenbasis of \(H_\varnothing(\mu)\) yields the variational inequality
\begin{equation}\label{eq:variational}
  \E_{\mu,\beta,L}\bigl[\rho(H_\varnothing(\mu)) + 3\abs{a}\bigr]
  \le \sigma\bigl(H_\varnothing(\mu)\bigr) + \frac{L \log 32}{\beta}
\end{equation}
for every state \(\sigma\) on the all-good spin space. In particular, setting \(\sigma = \E_{\mu,\beta,L}[\rho]\) cancels the energy expectation and proves the uniform defect-density bound
\begin{equation}\label{eq:defect-density}
  \frac{\E_{\mu,\beta,L}[\abs{a}]}{L} \le \frac{\log 32}{3\beta}.
\end{equation}
Because the diagonal vertex sector and perpendicular rows cancel identically in Proposition~\ref{prop:M-volume}, no equation of state for the vertex variables is needed.

\subsection{Majorana fermionization}\label{subsec:cooling-majorana}

On the all-good row, \(H_\varnothing(\mu) = -\mu L + \sum_{c=1}^4 H^{(c)}\) splits into four commuting copies of the critical transverse-field Ising chain~\cite{lsm1961,pfeuty1970} \(H^{(c)} = -\sum_{j=0}^{L-1}(X_{cj} X_{c,j+1} + Z_{cj})\) (with periodic index \(j + 1 \bmod L\)). On a single chain of length \(L\), define the parity operator \(P = \prod_{j=0}^{L-1} Z_j\) and the \(2L\) self-adjoint Jordan--Wigner Majorana operators
\begin{equation}\label{eq:majorana}
  \chi_{2j} = X_j \prod_{b < j} Z_b, \qquad
  \chi_{2j+1} = \ii X_j \prod_{b \le j} Z_b \qquad (0 \le j < L),
\end{equation}
obeying \(\{\chi_m, \chi_n\} = 2\delta_{mn}\). For \(s \in \{-1, +1\}\), define the quadratic Hamiltonians
\begin{equation}\label{eq:Q-quad}
  Q_s = \ii \sum_{m=0}^{2L-1} \chi_m \chi_{m+1}, \qquad \chi_{2L} = s \chi_0,
\end{equation}
where \(s = -1\) gives antiperiodic Neveu--Schwarz (NS) boundary conditions and \(s = +1\) gives periodic Ramond (R) boundary conditions. Direct multiplication shows \(\ii\chi_{2j}\chi_{2j+1} = -Z_j\) for all \(j\) and \(\ii\chi_{2j+1}\chi_{2j+2} = -X_j X_{j+1}\) for \(0 \le j \le L - 2\), while the seam term is \(\ii\chi_{2L-1}\chi_{2L} = s X_{L-1} X_0 P\). Thus replacing each periodic spin chain \(H^{(c)}\) by \(Q_{-1}\) changes the Hamiltonian solely at the seam bond by operator norm at most \(2\).

Define the Fourier modes and dispersion relation
\begin{equation}\label{eq:modes}
  d_v = \frac{1}{2\sqrt{L}} \sum_{m=0}^{2L-1} \ee^{\ii \pi v m / L} \chi_m, \qquad
  \epsilon_v = 4 \sin\Bigl(\frac{\pi v}{L}\Bigr).
\end{equation}
In the NS sector we take the \(L\) half-integer labels \(v = j + 1/2\) (\(0 \le j < L\)); in the R sector we take the \(L - 1\) integer labels \(v = 1, \dots, L - 1\) together with the complex zero mode \(d_* = (d_0 + \ii d_L)/\sqrt{2}\) of energy \(\epsilon_* = 0\). In both sectors the \(L\) operators satisfy canonical anticommutation relations (CAR) \(\{d_v, d_w^\dagger\} = \delta_{vw}\) and \(\{d_v, d_w\} = 0\), and Fourier inversion diagonalizes~\eqref{eq:Q-quad} as
\begin{equation}\label{eq:Q-diag}
  Q_s = \sum_v \epsilon_v \Bigl(d_v^\dagger d_v - \frac{1}{2}\Bigr).
\end{equation}
For any subset of distinct modes, the product of commuting vacancy projections \(\prod_v d_v d_v^\dagger\) has trace halved at each factor by cyclicity and \(d_v d_v^\dagger + d_v^\dagger d_v = 1\); at full length \(L\), all \(2^L\) occupation projections are mutually orthogonal rank-one projections summing to the identity. In particular, the NS vacuum projection \(\sigma_*^{\mathrm{1d}} = \prod_{j=0}^{L-1} d_{j+1/2} d_{j+1/2}^\dagger\) is a pure state, and the four-chain product vacuum \(\sigma_* = \bigotimes_{c=1}^4 \sigma_*^{\mathrm{1d}}\) annihilates every \(d_{cv}^\dagger d_{cv}\).

Inserting \(\sigma = \sigma_*\) into~\eqref{eq:variational} and transferring the four seam differences (total norm error at most \(4 \cdot 2 = 8\) on each side, giving \(16\)) proves that for every color \(c \in \{1,2,3,4\}\),
\begin{equation}\label{eq:energy-cost}
  \E_{\mu,\beta,L}\sum_{j=0}^{L-1} \epsilon_{j+1/2}\,\rho\bigl(d_{c,j+1/2}^\dagger d_{c,j+1/2}\bigr)
  \le 16 + \frac{L \log 32}{\beta}.
\end{equation}
For any cutoff \(r > 0\), at most \(2(rL + 1)\) modes lie within distance \(rL\) of the two spectral endpoints \(0\) and \(L\) (each having occupation at most \(1\)), while on the remaining modes the chord bound \(\sin(\pi x) \ge 2\min(x, 1-x)\) yields \(\epsilon_v \ge 4 \cdot 2 r \ge r\). Dividing~\eqref{eq:energy-cost} by \(rL\) gives
\begin{equation}\label{eq:exc-density}
  \frac{1}{L}\,\E_{\mu,\beta,L}\sum_{j=0}^{L-1} \rho\bigl(d_{c,j+1/2}^\dagger d_{c,j+1/2}\bigr)
  \le 2r + \frac{2}{L} + \frac{16/L + \log(32)/\beta}{r}.
\end{equation}
Sending \((\beta, L) \to (\infty,\infty)\) at arbitrary relative rates and then \(r \downarrow 0\) drives the mean fermionic excitation density to zero.

\subsection{Local nested commutators}\label{subsec:cooling-moments}

On each NS chain, introduce the localized annihilation operators
\[
  b_m = \frac{1}{\sqrt{L}} \sum_{j=0}^{L-1} \ee^{-\ii\pi(j+1/2)m/L}\, d_{j+1/2} \qquad (0 \le m < 2L).
\]
Then \(\chi_m = b_m + b_m^\dagger\) and Parseval's identity gives \(\sum_{m=0}^{2L-1} b_m^\dagger b_m = 2 \sum_{j=0}^{L-1} d_{j+1/2}^\dagger d_{j+1/2}\). For any fixed displacement \(d = n - m \in \Z\), the anticommutator \(\{b_m, \chi_n\} = L^{-1}\sum_{j=0}^{L-1} \ee^{\ii\pi(j+1/2)d/L}\) converges as \(L \to \infty\) to \(1\) if \(d = 0\) and to \((\ee^{\ii\pi d} - 1)/(\ii\pi d)\) if \(d \ne 0\).

For any fixed radius \(R \in \Nat\) around site \(i\), define the local error indicator \(q_R(i; a, \rho)\) by summing over all integer displacements \(d \in \{-R, \dots, R\}\) (evaluated at \(j = i + d \bmod L\), with multiplicity if \(L \le 2R\)): \(1\) if site \(j\) is bad, \(1\) if \(j = 0\) (the seam site), and all eight expectations \(\rho(b_{c,2j}^\dagger b_{c,2j}) + \rho(b_{c,2j+1}^\dagger b_{c,2j+1})\) over colors \(c\). Whenever \(L > 2R\) and \(q_R(i; a, \rho) < 1\), the displacements map injectively onto a window of radius \(R\) around \(i\) lying strictly inside a good segment away from the seam. For any product of Majorana operators inside the window, splitting the leftmost factor as \(\chi_m = b_m + b_m^\dagger\) and anticommuting \(b_m\) across the remaining operators of the same color (while commuting past distinct colors) bounds the boundary terms by \(\abs{\rho(b_m^\dagger A)}, \abs{\rho(A b_m)} \le \norm{A}\sqrt{\rho(b_m^\dagger b_m)} \le \sqrt{q_R}\). By induction on word length, every local Majorana monomial converges uniformly as \(L \to \infty\) and \(q_R \to 0\) to its translation-invariant infinite-volume NS vacuum contraction limit, without assuming Wick's theorem for finite-temperature Gibbs states.

To connect this local convergence to the optical measure \(\nu_{\beta,L}\), write \(O_i = 2 n_{R,i} - 1\) and \(O = \sum_{i=0}^{L-1} O_i\). On a good site, \(O_i = \prod_{c=1}^4 X_{ci}\). Because the constant shift \(-L/2\) commutes with \(H_a(\mu)\), the even optical moments~\eqref{eq:finite-moments} take the exact nested-commutator form
\begin{equation}\label{eq:even-moments}
  \int_{\R} \omega^{2k}\,d\nu_{\beta,L}(\omega)
  = \frac{\pi}{8L}\,\E_{\mu,\beta,L}\,\rho\Bigl(\bigl[O, \ad_{H_a}^{2k+1}(O)\bigr]\Bigr)
  \qquad (k \in \Nat),
\end{equation}
where \(\ad_H(A) = [H, A]\). Grouping each site's on-site term, four flips, and rightward bond into a local gate \(h_j\) of norm at most \(20\) (whether the seam bond is periodic or reversed in all colors), \(\ad_{H_a}^n(O_i)\) has support within radius \(2n\) of \(i\); at step \(n + 1\), at most \(4n + 3\) local gates overlap that support, and in the outer commutator at most \(4n + 1\) sites of \(O\) overlap it. Induction yields the factorial operator-norm bounds
\begin{equation}\label{eq:factorial-bounds}
  \norm{\ad_{H_a}^n(O_i)} \le 160^n n!, \qquad
  \norm{[O, \ad_{H_a}^n(O_i)]} \le 160^{n+1} (n + 1)!.
\end{equation}
Moreover, on a good interior window of radius \(R \ge 2n\) around \(i\) (with \(L > 2R\)), multiplying \(\ad_{H_a}^n(O_i)\) on the right by \(O_i\) produces a finite polynomial in local Majorana bilinears, and for each displacement \(q = j - i\) with \(\abs{q} \le 2n\) the product \(O_i O_j\) telescopes into a product of intervening \(XX\) bonds across all four colors. At odd \(n = 2k + 1\), \(\ad_{H_a}^{2k+1}(O_i)\) is skew-adjoint and commutes with \(O_j\) outside \(\abs{j - i} \le 2(2k + 1)\), so for each fixed displacement \(q\) with \(\abs{q} \le 2(2k + 1)\) the term \(\rho([O_{i+q}, \ad_{H_a}^{2k+1}(O_i)]) = -2\mathrm{Re}\,\rho(\ad_{H_a}^{2k+1}(O_i) O_{i+q})\) converges as \(L \to \infty\) and \(q_R \to 0\) to a displacement-dependent limit \(v_{k,q}\) independent of \(\mu\) and of the seam sign. Summing over \(\abs{q} \le 2(2k + 1)\) shows that the local summed commutator \(\rho([O, \ad_{H_a}^{2k+1}(O_i)])\) converges uniformly as \(L \to \infty\) and \(q_R \to 0\) to the common limit \(v_k = \sum_{\abs{q} \le 2(2k+1)} v_{k,q}\).

Averaging over all \(L\) sites \(i\), the spatial mean of \(q_R(i; a, \rho)\) equals \((2R + 1)L^{-1}\bigl(1 + \abs{a} + 2\sum_{c,v}\rho(d_{cv}^\dagger d_{cv})\bigr)\), whose Gibbs expectation vanishes as \((\beta, L) \to (\infty,\infty)\) by~\eqref{eq:defect-density} and~\eqref{eq:exc-density} (and equals \((2R + 1)/L \to 0\) in the product vacuum \(\sigma_*\)). Markov's inequality together with~\eqref{eq:factorial-bounds} therefore proves that for every \(k \in \Nat\),
\begin{equation}\label{eq:moment-conv}
  \lim_{(\beta, L) \to (\infty,\infty)} \int_{\R} \omega^{2k}\,d\nu_{\beta,L}(\omega)
  = \frac{\pi}{8} v_k
  = \lim_{L \to \infty} \frac{\pi}{8L}\,\sigma_*\Bigl(\bigl[O, \ad_{H_L^{\mathrm{ref}}}^{2k+1}(O)\bigr]\Bigr),
\end{equation}
where \(H_L^{\mathrm{ref}}\) is the all-good Hamiltonian with either sign on the four seam bonds.

\begin{theorem}[Unique cooling limit]\label{thm:M-cooling}
For every \(\mu \in (1/2, 2/3)\), there exists a unique finite Borel half-measure \(\nu_{\mathrm{cold}}\) such that:
\begin{enumerate}
  \item \(\nu_{\beta,L} \to \nu_{\mathrm{cold}}\) weakly as \((\beta, L) \to (\infty,\infty)\) in the product filter \(\R \times \Nat\), with no restriction on the relative rates of \(\beta\) and \(L\);
  \item for every selection \(\beta \mapsto \nu_\beta\) of fixed-temperature weak bulk accumulation points, \(\nu_\beta \to \nu_{\mathrm{cold}}\) weakly as \(\beta \to \infty\).
\end{enumerate}
\end{theorem}

\begin{proof}
By~\eqref{eq:even-moments} and~\eqref{eq:factorial-bounds}, every finite-volume measure \(\nu_{\beta,L}\) is supported on \([0,\infty)\) and satisfies the uniform even-moment bound
\[
  \int_{\R} \omega^{2k}\,d\nu_{\beta,L}(\omega) \le M_k := \frac{\pi}{8}\,160^{2k+2}(2k + 2)! \qquad (k \in \Nat).
\]
In particular, total mass and second moments are uniformly bounded, placing \(\{\nu_{\beta,L}\}\) inside a weakly compact set \(\mathcal{K}\). For any weak cluster point \(\nu\) along any net, truncating \(\omega^{2k}\) at height \(R^{2k}\) omits at most \(M_{k+1}/R^2\), so \(\nu\) inherits both support on \([0,\infty)\) and all even moments \(\int \omega^{2k}\,d\nu(\omega) = \frac{\pi}{8} v_k \le M_k\).

For \(\abs{t} \le 1/640\), using \((2k+1)(2k+2) \le (2 \cdot 2^k)^2 = 4 \cdot 4^k\) and \((160 t)^2 \le 1/16\), we have
\[
  \frac{t^{2k}}{(2k)!} M_k \le \frac{\pi}{8} \cdot 160^2 \cdot 4 \cdot 4^{-k},
\]
so \(\cosh(t\omega)\) and \(\ee^{t\omega}\) are integrable with respect to every cluster point \(\nu\) on \(\abs{t} \le 1/640\), and the moment-generating function of the symmetrized measure \(\tilde{\nu}(E) = \nu(E) + \nu(-E)\) is given by its convergent Taylor series \(\sum_{k=0}^\infty \frac{t^{2k}}{(2k)!} \int \omega^{2k}\,d\tilde{\nu}(\omega)\). Analytic continuation across the vertical strip \(\abs{\mathrm{Re}\,z} < 1/640\) identifies the Fourier characteristic functions of any two cluster points on \(\R\), hence identifies \(\tilde{\nu}\) and (by pushing forward under \(\omega \mapsto \abs{\omega}\), which gives \(2\nu\) including any atom at zero) uniquely determines \(\nu = \nu_{\mathrm{cold}}\). Compactness and uniqueness prove joint convergence \(\nu_{\beta,L} \to \nu_{\mathrm{cold}}\).

For Part~(2), fix any bounded continuous test \(f\) and \(\varepsilon > 0\). Joint convergence provides \((\beta_0, L_0)\) such that \(\abs{\int f\,d\nu_{\beta,L} - \int f\,d\nu_{\mathrm{cold}}} < \varepsilon/2\) for all \(\beta \ge \beta_0\) and \(L \ge L_0\). For any fixed \(\beta \ge \max(\beta_0, 1)\), passing to an ultrafilter converging to the accumulation point \(\nu_\beta\) preserves the bound \(\abs{\int f\,d\nu_\beta - \int f\,d\nu_{\mathrm{cold}}} \le \varepsilon/2 < \varepsilon\), proving \(\nu_\beta \to \nu_{\mathrm{cold}}\).
\end{proof}

\section{Critical Majorana Form Factors}\label{sec:determinant}

Equation~\eqref{eq:moment-conv} and the moment uniqueness established in Theorem~\ref{thm:M-cooling} reduce the identification of \(\nu_{\mathrm{cold}}\) to evaluating the weak limit of a purely \(\mu\)-independent reference sequence built from four critical Majorana chains in the product NS vacuum. We compute its exact finite-volume transition probabilities as Cauchy determinants and establish their asymptotic amplitude in terms of canonical Barnes \(G\)-function products.

\subsection{Parity-matched reference spectrum}\label{subsec:det-seam}

On a single chain of length \(L\), the parity operator \(P = \prod_j Z_j\) anticommutes with every Majorana operator \(\chi_m\) and hence with every NS annihilator \(d_{j+1/2}\). The rank-one NS vacuum projection \(P_{\mathrm{NS}} = \sigma_*^{\mathrm{1d}}\) therefore has a definite parity eigenvalue \(p \in \{-1, +1\}\). Choose the seam bond of the reference spin Hamiltonian to be \(-p X_{L-1} X_0\) on every color; this matches \(Q_{-1}\) on the parity-\(p\) subspace and \(Q_{+1}\) on the opposite parity-\(-p\) subspace, and is valid in~\eqref{eq:moment-conv} without presupposing the finite-size parity sign \(p\).

For any subset \(T \subseteq \{0, 1, \dots, L - 1\}\) (where \(0\) indexes the complex R zero mode \(d_*\)), let \(P_T\) denote the rank-one R occupation projection onto the state with modes \(T\) occupied. Because \(X_j\) anticommutes with \(P\), every nonzero transition amplitude \(B_T(j) = P_T X_j P_{\mathrm{NS}}\) maps parity \(p\) into parity \(-p\). Evaluating the two vacuum sine sums via telescoping \(\sin(\pi(j+b)/L)\sin(\pi/(2L))\) yields \(E_{\mathrm{NS}} = -2\csc a\) and \(E_{\mathrm{R}} = -2\cot a\) with \(a = \pi/(2L)\), so the single-chain transition energy is strictly positive:
\begin{equation}\label{eq:single-gap}
  \Delta_L(T) = \delta_L + \sum_{k \in T} 4\sin\Bigl(\frac{\pi k}{L}\Bigr),
  \qquad
  \delta_L = 2\tan\Bigl(\frac{\pi}{4L}\Bigr) > 0.
\end{equation}
On the four-chain product, resolving the identity between \(P_{\mathrm{NS}}^{\otimes 4}\) and \(\bigotimes_{c=1}^4 P_{T_c}\) yields the discrete reference optical half-measure \(\nu_L^{\mathrm{ref}}\) placing weight
\begin{equation}\label{eq:ref-weight}
  \frac{\pi}{4L}\,E(\mathbf{T})\,
  \Biggl\lVert \sum_{j=0}^{L-1} \bigotimes_{c=1}^4 B_{T_c}(j) \Biggr\rVert_{\HS}^2,
  \qquad
  E(\mathbf{T}) = \sum_{c=1}^4 \Delta_L(T_c),
\end{equation}
at energy \(E(\mathbf{T})\). Orthogonality of distinct R projections matches all even moments of \(\nu_L^{\mathrm{ref}}\) to the right-hand side of~\eqref{eq:moment-conv}, so \(\nu_L^{\mathrm{ref}} \to \nu_{\mathrm{cold}}\) weakly as \(L \to \infty\). In particular, \(\nu_{\mathrm{cold}}\) is independent of \(\mu \in (1/2, 2/3)\).

To evaluate the coherent sum over \(j\) in~\eqref{eq:ref-weight}, let \(U\) shift the spins by one site to the right, set \(Z = Z_0\) and \(F = \prod_{j \ne 0} Z_j\), and define the real orthogonal operators
\[
  C = \frac{1}{2}(1 + Z + F - ZF), \qquad T_{\mathrm{R}} = C U, \qquad T_{\mathrm{NS}} = Z T_{\mathrm{R}}.
\]
Conjugation by \(T_{\mathrm{R}}\) shifts the Majorana indices by two with periodic wrap, while \(T_{\mathrm{NS}}\) shifts them by two with antiperiodic wrap, giving \(d_v T = \ee^{2\pi\ii v/L} T d_v\) on the respective mode grids (with phase \(1\) on both real R endpoints). Because \(\chi_m^t = (-1)^m \chi_m\) preserves both vacuum projections under transposition, \(P_{\mathrm{NS}}\) and \(P_{\varnothing}\) are symmetric, so their translation eigenvalues are real signs \(\pm 1\). Multiplying by \(d_v^\dagger\) shifts the R translation eigenvalue by \(\ee^{2\pi\ii v/L}\), and \(T_{\mathrm{R}} X_j = X_{j+1} T_{\mathrm{NS}}\) for \(j + 1 < L\). On the four-chain tensor product, the fourth power of the ratio of vacuum signs equals \(1\), so summing the geometric series over \(j = 0, \dots, L - 1\) retains precisely those tuples \(\mathbf{T} = (T_1, T_2, T_3, T_4)\) obeying the momentum selection rule
\begin{equation}\label{eq:momentum-rule}
  \prod_{c=1}^4 \prod_{k \in T_c} \ee^{2\pi\ii k/L} = 1,
\end{equation}
for which the squared Hilbert--Schmidt norm in~\eqref{eq:ref-weight} equals \(L^2 \prod_{c=1}^4 \norm{B_{T_c}(0)}_{\HS}^2\).

\subsection{Exact Cauchy determinant overlaps}\label{subsec:det-cauchy}

Factorized finite-volume spin form factors for the quantum Ising chain have been derived via fermionic methods~\cite{iorgov2011}; here we derive the required critical overlap directly, including the Ramond zero mode, without any assumption that the overlap matrix is invertible. Fix one color and let \(S = T \setminus \{0\} \subseteq \{1,\dots,L-1\}\). Take the \(L\) R-sector annihilators with creation and annihilation exchanged on \(T\) as \(a_1, \dots, a_L\), and set \(b_j = X_0 d_{j+1/2} X_0\) (\(0 \le j < L\)). Define the \(L \times L\) overlap matrix \(D\) by \(\{a_i, b_j^\dagger\} = D_{ij} I\). Forming the ordered creation products \(A = \prod_i a_i^\dagger\) and \(B = \prod_j b_j^\dagger\), we have \(A^\dagger A = P_a = P_T\), \(A A^\dagger = Q_a\), \(B^\dagger B = P_b = X_0 P_{\mathrm{NS}} X_0\), and \(B B^\dagger = Q_b\). Inductively anticommuting the first annihilator of \(A^\dagger\) across \(B\) and annihilating \(P_a\) on the right produces the Laplace expansion \(A^\dagger B P_a = (\det D) P_a\). Taking squared Hilbert--Schmidt norms and using \(B P_a B^\dagger = \Tr(P_b P_a) Q_b\) yields
\begin{equation}\label{eq:wedge-det}
  \abs{\det D}^2 = \Tr(P_b P_a)\,\Tr(Q_a Q_b),
\end{equation}
without any assumption that \(D\) is invertible. Introducing the unitary Majorana conjugator \(K = \prod_{j=0}^{L-1} \chi_{2j+1}\), direct anticommutation gives \(\chi_m K = (-1)^L K \chi_m^t\), which extends by linearity to \(X_0 d_{j+1/2} X_0 = L^{-1/2} X_0 - d_{j+1/2}\) and maps \(P_a, P_b\) to \(Q_a = K P_a^t K^\dagger\) and \(Q_b = K P_b^t K^\dagger\). Thus \(\Tr(Q_a Q_b) = \Tr(P_b P_a) = \norm{B_T(0)}_{\HS}^2\), proving \(\norm{B_T(0)}_{\HS}^2 = \abs{\det D}\) identically.

Now put \(z_x = \ee^{\ii\pi x/L}\), \(v_j = j + 1/2\) (\(0 \le j < L\)), and \(u_i = (-1)^{\mathbf{1}_{i \in S}} i\) for \(i \in \{0,\dots,L-1\}\). For any periodic integer label \(u\), summing the geometric series with the sign flip at \(m = 0\) gives
\[
  \{d_u, b_j^\dagger\} = \frac{1}{2L}\biggl(2 - \sum_{m=0}^{2L-1} \Bigl(\frac{z_u}{z_{v_j}}\Bigr)^m\biggr)
  = \frac{z_u}{L(z_u - z_{v_j})}.
\]
The complex zero-mode row \(d_*\) (or \(d_*^\dagger\)) combines the \(u = 0\) and \(u = L\) rows with coefficients \((1, \pm \ii)/\sqrt{2}\). Because adding or omitting the zero mode flips the R-sector parity, at least one of the two projections \(T = S\) and \(T = S \cup \{0\}\) has zero transition amplitude from \(P_{\mathrm{NS}}\), while neither~\eqref{eq:single-gap} nor~\eqref{eq:momentum-rule} depends on whether \(0 \in T\). Adding the two signed determinants before taking the modulus therefore gives the exact sum \(P_L(S) = \norm{B_S(0)}_{\HS}^2 + \norm{B_{S \cup \{0\}}(0)}_{\HS}^2\) as a single Cauchy determinant:
\begin{equation}\label{eq:cauchy-prob}
  P_L(S) = \sqrt{2}\,\left\lvert \det_{0 \le i,j < L} \frac{z_{u_i}}{L(z_{u_i} - z_{v_j})} \right\rvert > 0.
\end{equation}

Clearing the first column of a Cauchy matrix \((z_i - w_j)^{-1}\) by a unit lower-triangular factor reduces it inductively to the ratio of within-grid and cross-grid chord products, confirming \(P_L(S) > 0\) since the two grids are disjoint. Writing \(a = \pi/(2L)\), \(\ell(x) = \log\abs{\sin(ax)}\) (with \(\ell(0) = 0\) for omitted diagonals), \(c(x) = \log\abs{\cos(ax)}\), \(H(x,y) = \ell(x - y) - \ell(x + y)\), and \(p_L = P_L(\varnothing)\), flipping the rows \(i \in S\) from \(+i\) to \(-i\) gives
\begin{align}
  \log P_L(S) &= \log p_L + \sum_{n \in S} \log w_L(n) + \sum_{\substack{n,m \in S \\ n \ne m}} H(n, m), \label{eq:log-PL}\\
  \log w_L(n) &= -\log 2 + 2\sum_{j=1}^n \bigl[c(j - 1) - c(j - \half) + \ell(j - \half) - \ell(j)\bigr], \label{eq:log-wL}
\end{align}
with the reflection symmetry \(w_L(L - n) = w_L(n)\).

\subsection{Asymptotic Barnes normalization}\label{subsec:det-barnes}

Introduce the flat Cauchy product and Wallis coefficients
\begin{equation}\label{eq:flat-wallis}
  D_L^{\mathrm{C}} = \pi^{-L}
    \frac{\prod_{0 \le i < j < L} (j - i)^2}{\prod_{0 \le i,j < L} \abs{i - j - \half}},
  \qquad
  b_n = \prod_{j=1}^n \frac{j - \half}{j},
  \qquad
  r_n = \log\bigl[\pi(n + \half) b_n^2\bigr].
\end{equation}
Note that \(\log D_L^{\mathrm{C}} = -L\log\pi + \sum_{0 \le i \ne j < L} \log\abs{i - j} - \sum_{i,j=0}^{L-1} \log\abs{i - j - \half}\) (omitting the diagonal \(i = j\) only in the numerator sum, while retaining the diagonal terms \(\abs{-1/2} = 1/2\) in the denominator), and adding the \(L\)-th row and column yields the exact step \(\log D_{n+1}^{\mathrm{C}} - \log D_n^{\mathrm{C}} = -r_n\). Since \(r_n - r_{n+1} = \log\frac{(2n+2)^2}{(2n+1)(2n+3)}\) is sandwiched between the forward decreases of \(\frac{1}{4(n+1)}\) and \(\frac{1}{4n}\) by \(1 - x^{-1} \le \log x \le x - 1\), summing to infinity (using the Wallis limit \(n b_n^2 \to 1/\pi\), so \(r_n \to 0\)) proves
\begin{equation}\label{eq:wallis-bounds}
  \frac{1}{4(n + 1)} \le r_n \le \frac{1}{4n} \qquad (n \ge 1), \qquad
  \lim_{n \to \infty} n r_n = \frac{1}{4}.
\end{equation}
Comparing \(r_n\) with \(\frac{1}{4}\log(1 + 1/n)\) makes the successive differences of \(\log D_L^{\mathrm{C}} + \frac{1}{4}\log L\) absolutely summable, proving convergence of \(L^{1/4} D_L^{\mathrm{C}}\) to a strictly positive limit \(\mathcal{A}\).

To identify \(\mathcal{A}\) explicitly, recall the canonical Weierstrass product for the Barnes \(G\)-function~\cite{barnes1900,dlmf517}: for real \(z > -1\) and \(k \ge 1\), set
\begin{align}\label{eq:barnes-def}
  q_k(z) &= k\log\Bigl(1 + \frac{z}{k}\Bigr) - z + \frac{z^2}{2k}, \nonumber\\
  G(1 + z) &= \exp\!\left[\frac{z}{2}\log(2\pi) - \frac{z + (1 + \gamma)z^2}{2} + \sum_{k=1}^\infty q_k(z)\right],
\end{align}
where \(\gamma\) is the Euler--Mascheroni constant.

\begin{theorem}[Canonical Barnes product amplitude]\label{thm:M-amplitude}
For \(z = \pm 1/2\), the series \(\sum_{k=1}^\infty q_k(z)\) converges absolutely, and the rescaled flat Cauchy product converges to
\begin{equation}\label{eq:barnes-limit}
  \lim_{L \to \infty} L^{1/4} D_L^{\mathrm{C}}
  = G\Bigl(\frac{1}{2}\Bigr) G\Bigl(\frac{3}{2}\Bigr) =: \mathcal{A} > 0.
\end{equation}
\end{theorem}

\begin{proof}
For \(\abs{z} = 1/2\) and \(k \ge 1\), Taylor's remainder for \(\log(1 + u)\) after two terms gives \(\abs{q_k(z)} \le k(1/(2k))^3/(1 - 1/(2k)) \le k^{-2}\), proving absolute summability. Pairing \(z = +1/2\) and \(z = -1/2\) yields the exact algebraic identity
\[
  q_k\Bigl(\frac{1}{2}\Bigr) + q_k\Bigl(-\frac{1}{2}\Bigr)
  = k\log\Bigl(1 - \frac{1}{4k^2}\Bigr) + \frac{1}{4k}
  = k(r_k - r_{k-1}) + \frac{1}{4k}.
\]
Summing by parts from \(k = 1\) to \(L\) using \(\log D_k^{\mathrm{C}} - \log D_{k-1}^{\mathrm{C}} = -r_{k-1}\) produces
\[
  \sum_{k=1}^L \Bigl[q_k\Bigl(\frac{1}{2}\Bigr) + q_k\Bigl(-\frac{1}{2}\Bigr)\Bigr]
  = \log D_L^{\mathrm{C}} + L r_L + \frac{1}{4} H_L,
\]
where \(H_L = \sum_{k=1}^L k^{-1}\) is the \(L\)-th harmonic number. Subtracting \(L r_L \to 1/4\) and \(\frac{1}{4}(H_L - \log L) \to \gamma/4\) gives
\[
  \lim_{L \to \infty} \Bigl(\log D_L^{\mathrm{C}} + \frac{1}{4}\log L\Bigr)
  = -\frac{1 + \gamma}{4} + \sum_{k=1}^\infty \Bigl[q_k\Bigl(\frac{1}{2}\Bigr) + q_k\Bigl(-\frac{1}{2}\Bigr)\Bigr]
  = \log\Bigl[G\Bigl(\frac{1}{2}\Bigr) G\Bigl(\frac{3}{2}\Bigr)\Bigr],
\]
since the terms linear in \(z\) in~\eqref{eq:barnes-def} cancel between \(z = -1/2\) and \(z = +1/2\). Exponentiating yields~\eqref{eq:barnes-limit}.
\end{proof}

The flat Cauchy determinant~\eqref{eq:flat-wallis} and its asymptotic normalization \(\mathcal{A} = G(1/2)G(3/2)\) reproduce the classical critical Ising spin-correlation amplitude~\cite{pfeuty1970,deift2013}, evaluated here by a direct self-contained summation-by-parts proof from the canonical product~\eqref{eq:barnes-def}.

Finally, writing \(\sinc(x) = \sin(x)/x\) for \(x \ne 0\) and \(\sinc(0) = 1\), set \(S_0(x) = \log\sinc(\pi x/2)\) and \(C_0(x) = \log\cos(\pi x/2)\), both smooth on \([-1, 1]\) and \([-1/2, 1/2]\) respectively. The difference between \(\log p_L\) and \(\log(\sqrt{2}\,D_L^{\mathrm{C}})\) equals \(G_L(0) - G_L(1/(2L))\), where \(G_L(t) = \sum_{i,j=0}^{L-1} S_0((i - j)/L + t)\) is even and obeys the telescoping identity \(G_L(1/L) - G_L(0) = S_0(1) - S_0(0) = \log(2/\pi)\). Comparing central second differences of \(S_0\) at steps \(1/(2L)\) and \(1/L\) via the exact integral representation \(h^{-2}[f(x+h) - 2f(x) + f(x-h)] = \int_0^1\!\int_0^1 f''(x - h + sh + th)\,ds\,dt\) proves \(G_L(0) - G_L(1/(2L)) \to -\frac{1}{4} S_0(1) = \frac{1}{4}\log(\pi/2)\), and therefore
\begin{equation}\label{eq:LpL4}
  \lim_{L \to \infty} L p_L^4 = 2\pi \mathcal{A}^4.
\end{equation}
Applying the same midpoint second-difference identity to each summand of~\eqref{eq:log-wL} yields a uniform constant \(C > 0\) such that for every \(L \ge 1\) and every \(1 \le n \le L/2\),
\begin{equation}\label{eq:single-error}
  \log w_L(n) = \log\Bigl(\frac{b_n^2}{2}\Bigr) - C_0\Bigl(\frac{n}{L}\Bigr) - S_0\Bigl(\frac{n}{L}\Bigr) + e_{Ln},
  \qquad
  \abs{e_{Ln}} \le \frac{C n}{L^2},
\end{equation}
uniformly across arbitrary numbers of excitations.

\section{Low-Frequency Zero-Temperature Optical Density}\label{sec:density}

We now assemble the exact finite-volume form factors of Section~\ref{sec:determinant} into a scaling limit on four-color weighted strict partitions, derive the continuous positive low-frequency optical density \(g(\omega)\) on \((0, 1)\) with \(g(0) = \sigma_0\), and deduce the full microscopic separation of the four limit orders~\eqref{eq:order-I}--\eqref{eq:order-IV}.

\subsection{Four-color strict partitions}\label{subsec:dens-part}

A \emph{strict partition} \(P\) is a finite subset of \(\{1, 2, \dots\}\) with size \(\abs{P}_1 = \sum_{i \in P} i\). Define the single-color and four-color weights
\begin{equation}\label{eq:part-weight}
  B(P) = \prod_{i \in P} \frac{b_i^2}{2}
    \prod_{\substack{i,j \in P \\ i < j}} \Bigl(\frac{i - j}{i + j}\Bigr)^2,
  \qquad
  W(p) = \prod_{c=1}^4 B(p_c),
  \qquad
  \abs{p} = \sum_{c=1}^4 \abs{p_c}_1,
\end{equation}
where \(p = (p_1, p_2, p_3, p_4)\) is a four-tuple of strict partitions and \(B(\varnothing) = 1\). The single-color weights \(B(P)\) correspond to Borodin's multiplicative central measures \(M_{\alpha, m}\) on the Schur graph~\cite{borodin1999} at \(\alpha = 1/4\), with \(B(P) = \frac{(1/8)_m}{m!}\,M_{1/4, m}(P)\) for \(m = \abs{P}_1\); below we give a self-contained derivation of the balance identities and moment bounds needed for our four-color scaling limit. Set \(a_i = i(i - 1)\) and \(d_i = i(i + 1)\). A down move replaces a part \(i \in P\) by \(i - 1\) (deleting \(0\)), while an up move replaces \(i \in P\) by \(i + 1\) (with \(i = 0\) inserting a new part \(1\)). Define the nonnegative rates
\begin{equation}\label{eq:rates}
  D_i(P) = i \prod_{j \in P \setminus \{i\}} \frac{a_i - d_j}{a_i - a_j}, \qquad
  U_i(P) = \frac{(i + \half)^2}{i + 1} \prod_{j \in P \setminus \{i\}} \frac{d_i - a_j}{d_i - d_j}, \qquad
  U_0(P) = \frac{1}{8} \prod_{j \in P} \frac{a_j}{d_j},
\end{equation}
which vanish automatically whenever a move would collide with an already occupied part.

For distinct numbers \(u_i\), \(t \in \R\), and \(x \in \R \setminus \{u_i : i \in P\}\), defining \(R_i = i \prod_{j \in P \setminus \{i\}} (1 + t j / (u_i - u_j))\), induction on \(\abs{P}\) by partial-fraction decomposition proves the rational identity
\begin{equation}\label{eq:residue-id}
  \prod_{i \in P} \Bigl(1 + \frac{t i}{x - u_i}\Bigr) = 1 + \sum_{i \in P} \frac{t R_i}{x - u_i},
  \qquad
  \sum_{i \in P} R_i = \abs{P}_1.
\end{equation}
Setting \(u_i = a_i\), \(t = -2\) gives \(\sum_{i \in P} D_i(P) = \abs{P}_1\); setting \(u_i = d_i\), \(t = 2\) gives \(U_i(P) = R_i(1 + 1/(4 d_i))\), and evaluating~\eqref{eq:residue-id} at \(x = 0\) gives \(U_0(P) = \frac{1}{8} - \sum_{i \in P} R_i/(4 d_i)\), whence \(U_0(P) + \sum_{i \in P} U_i(P) = \abs{P}_1 + \frac{1}{8}\). Direct factorization of \(a_{i+1} = d_i\) verifies exact detailed balance \(B(P') D_{i+1}(P') = B(P) U_i(P)\) for every legal up move \(P \to P'\) (including insertion at \(i = 0\)). Summing over all four colors yields, for every test function \(F\) on four-tuples of strict partitions,
\begin{equation}\label{eq:level-balance}
  \Bigl(n + \frac{1}{2}\Bigr) \sum_{\abs{p} = n} W(p)\, F(p)
  = \sum_{\abs{p} = n + 1} W(p)\, (\mathcal{D} F)(p),
  \qquad
  (\mathcal{D} F)(p) = \sum_{c=1}^4 \sum_{i \in p_c} D_i(p_c)\, F(p^{c,i-}),
\end{equation}
where \(p^{c,i-}\) applies the down move at \(i\) in color \(c\) (since colliding down moves carry rate \(D_i(p_c) = 0\), only legal down moves to level \(n\) contribute). Setting \(F \equiv 1\) and starting from \(W(\varnothing) = 1\) inductively proves the exact level normalization \(\sum_{\abs{p} = n} W(p) = b_n\). Let \(\E_n\) denote expectation with respect to the probability measure \(W(p)/b_n\) on level \(n\).

To establish moment convergence without a two-sided asymptotic expansion, observe that for any increasing function \(f\) on \(\{1, 2, \dots\}\),
\begin{equation}\label{eq:down-bias}
  \sum_{i \in P} D_i(P)\, f(i) \le \sum_{i \in P} i\, f(i).
\end{equation}
Indeed, insert the largest part \(k = \max P\) last: every smaller part \(i \in P \setminus \{k\}\) acquires the factor \(1 - 2k/(a_i - a_k) > 1\), so its down rate increases, while by \(\sum D_i = \abs{P}_1\) the total increase equals the deficit \(k - D_k(P)\) weighted by \(f(i) - f(k) \le 0\), proving~\eqref{eq:down-bias} by induction. Now let \(Q_{c,r}(p) = \sum_{i \in p_c} i^r\) (\(r \ge 1\)), and let \(F\) be any finite product of such colored power sums of total degree \(d = \sum r\). Under a down move at \(i\) in color \(c\), a factor \(Q_{c,r}\) drops by \(i^r - (i - 1)^r \le r i^{r-1}\); applying~\eqref{eq:down-bias} with \(f(i) = i^{r-1}\) shows that the weighted total loss in \(\mathcal{D} F\) is at most \(d F(p)\), giving \((\mathcal{D} F)(p) \ge (\abs{p} - d) F(p)\). By~\eqref{eq:level-balance} and \(b_{n+1}/b_n = (n + 1/2)/(n + 1)\),
\begin{equation}\label{eq:mono-moment}
  (n + 1 - d)\,\E_{n+1}[F] \le (n + 1)\,\E_n[F].
\end{equation}
For \(n \ge d\), put \(x = n + 1 - d > 0\); Bernoulli's inequality \((1 + 1/x)^d \ge 1 + d/x\) yields \((x + d) x^d \le x (x + 1)^d\), so \(\E_n[F] / (n + 1 - d)^d\) is nonnegative and nonincreasing for \(n \ge d\), hence convergent. Consequently \(\E_n[F]/n^d\) converges for every monomial \(F\).

Encode each level-\(n\) partition (\(n \ge 1\)) as a probability measure on the compact metric space \(Y = \{1,2,3,4\} \times [0,1]\) via
\begin{equation}\label{eq:emp-shape}
  \rho_p = \sum_{c=1}^4 \sum_{i \in p_c} \frac{i}{n}\,\delta_{(c,\, i/n)} \in \mathcal{P}(Y),
\end{equation}
allowing mass carried by parts \(i = o(n)\) to accumulate at \((c, 0)\) while retaining its color. For every \(c\) and \(r \ge 1\), \(\int_Y \mathbf{1}_{\{c\}}(c') u^{r-1}\,d\rho_p(c', u) = Q_{c,r}(p)/n^r\). Because polynomials on each color interval are dense in \(C(Y)\), finite products of these integrals separate points of the compact metrizable space \(\mathcal{P}(Y)\) and span a dense algebra in \(C(\mathcal{P}(Y))\) by Stone--Weierstrass. Convergence of all expectations \(\E_n[F]/n^d\) therefore implies weak convergence of the law of \(\rho_p\) to a unique probability law \(\mathcal{P}_*\) on \(\mathcal{P}(Y)\), and of two independent level-\(n\) samples \((\rho_p, \rho_q)\) to the product law \(m = \mathcal{P}_* \otimes \mathcal{P}_*\) on \(\mathcal{P}(Y)^2\).

\subsection{Compact energy inversion}\label{subsec:dens-cold}

Because \(\nu_L^{\mathrm{ref}} \to \nu_{\mathrm{cold}}\) along all \(L \to \infty\), it suffices to compute the weak limit along the subsequence \(L = 8M\) (\(M \to \infty\)). Fix any nonnegative bounded continuous test function \(f : \R \to [0,\infty)\) vanishing on \([1, \infty)\) (allowing \(f(0) > 0\)). Every nonzero R mode \(k \in \{1,\dots,L-1\}\) has energy \(4\sin(\pi k/L) \ge 8\min(k, L - k)/L\). Hence every transition with total energy \(E < 1\) contains no midpoint mode \(k = L/2\) and splits uniquely on each color into small-index modes \(p_c \subset \{1,\dots,L/2 - 1\}\) and reflected modes \(L - q_c\) (\(q_c \subset \{1,\dots,L/2 - 1\}\)) satisfying \(8(\abs{p} + \abs{q}) < L\). The momentum congruence~\eqref{eq:momentum-rule} reads \(\abs{p} - \abs{q} \equiv 0 \pmod{L}\), which under \(\abs{p} + \abs{q} < L/8\) forces exact level matching \(\abs{p} = \abs{q} = n \le M\). Thus
\begin{equation}\label{eq:paired-sum}
  \int_{\R} f\,d\nu_L^{\mathrm{ref}} = \sum_{n=0}^{M} T_{Ln}, \qquad
  T_{Ln} = \frac{\pi L}{4} \sum_{\abs{p} = \abs{q} = n} E(p,q)\,f\bigl(E(p,q)\bigr)
    \prod_{c=1}^4 P_L\bigl(p_c \cup (L - q_c)\bigr),
\end{equation}
where \(E(p,q) = h_L + \sum_{c=1}^4 \bigl(\sum_{i \in p_c} 4\sin(\pi i/L) + \sum_{i \in q_c} 4\sin(\pi i/L)\bigr)\) and \(h_L = 8\tan(\pi/(4L))\).

For \(s \in [0, 1/8]\) and \(z = (\rho, \tau) \in \mathcal{P}(Y)^2\), define the jointly continuous functionals
\begin{align}
  v(s, z) &= \int_Y 4\pi \sinc(\pi s u)\,d(\rho + \tau)(c, u), \qquad
  e(s, z) = s v(s, z), \label{eq:soft-energy}\\
  j(s, z) &= \int_Y 4\pi \cos(\pi s u)\,d(\rho + \tau)(c, u), \qquad
  \partial_s e(s, z) = j(s, z). \label{eq:soft-vel}
\end{align}
On \(s \in [0, 1/8]\), since \(0 \le \pi s u \le \pi/8 < \pi/3\), we have \(4\pi \le j(s, z) \le v(s, z)\) everywhere, with \(v(0, z) = j(0, z) = 8\pi\) and \(e(1/8, z) \ge \pi/2 > 1\). For \(u, u'\) near \(0\), define the continuous kernels
\[
  K_s(u, u') = \frac{S_0(u - u') - S_0(u + u')}{u u'}, \qquad
  K_c(u, u') = \frac{C_0(u + u') - C_0(u - u')}{u u'},
\]
extended continuously to \([0, 1/8]^2\) via the double-integral representation of symmetric second differences, and set
\begin{equation}\label{eq:psi-kernel}
  \Psi(s, z) = s^2 \iint \mathbf{1}_{\{c=c'\}} \bigl[K_s(s u, s u')\,d\rho\,d\rho + K_s(s u, s u')\,d\tau\,d\tau + 2 K_c(s u, s u')\,d\rho\,d\tau\bigr],
\end{equation}
which is jointly continuous on \([0, 1/8] \times \mathcal{P}(Y)^2\) with \(\Psi(0, z) = 0\). Substituting~\eqref{eq:log-PL} and~\eqref{eq:single-error} into the four-color product (noting that the double-angle identity \(-S_0(2u) = -S_0(u) - C_0(u)\) absorbs the diagonal smooth terms of~\eqref{eq:single-error}) yields, with \(s = n/L\) and \(z = (\rho_p, \rho_q)\),
\begin{equation}\label{eq:joined-prob}
  \prod_{c=1}^4 P_L\bigl(p_c \cup (L - q_c)\bigr)
  = p_L^4\, W(p) W(q)\,\exp\bigl(\Psi(s, z) + R_L(p, q)\bigr),
  \qquad
  \abs{R_L(p, q)} \le \frac{2 C n}{L^2}.
\end{equation}

The zero-level term \(T_{L0} = \frac{\pi}{4}(L p_L^4) h_L f(h_L)\) vanishes as \(L \to \infty\) by~\eqref{eq:LpL4} and \(h_L \to 0\). For \(1 \le n \le M\), writing \(\sum_{n=1}^M T_{Ln} = \int_0^{1/8} L T_{L, \lceil L t \rceil}\,dt\) and using~\eqref{eq:LpL4}, \(n b_n^2 \to 1/\pi\), weak convergence of \((\rho_p, \rho_q)\) to \(m = \mathcal{P}_* \otimes \mathcal{P}_*\), uniform boundedness of \(L p_L^4\), \(n b_n^2\), \(L h_L\), and \(\abs{R_L} \le C/(4L)\), dominated convergence gives
\begin{align}\label{eq:cold-integral}
  \int_{\R} f\,d\nu_{\mathrm{cold}}
  &= \sigma_0 \int_0^{1/8} \int_{\mathcal{P}(Y)^2} v(t, z)\,f\bigl(e(t, z)\bigr)\,\ee^{\Psi(t, z)}\,dm(z)\,dt, \nonumber\\
  \sigma_0 &= \frac{\pi}{4}(2\pi \mathcal{A}^4)\frac{1}{\pi} = \frac{\pi}{2}\mathcal{A}^4.
\end{align}

Because \(t \mapsto e(t, z)\) is strictly increasing with \(\partial_t e(t, z) = j(t, z) \ge 4\pi\) from \(e(0, z) = 0\) to \(e(1/8, z) > 1\), the continuous injection \((t, z) \mapsto (e(t, z), z)\) on the compact space \([0, 1/8] \times \mathcal{P}(Y)^2\) admits a jointly continuous inverse \(r(\omega, z) \in [0, 1/8]\) solving \(e(r(\omega, z), z) = \omega\) on \(\omega \in [0, 1]\), which we extend continuously to all \(\omega \in \R\) by clipping \(\omega\) to \([0, 1]\). Exchanging integrals by Fubini's theorem and changing variables \(\omega = e(t, z)\) (\(d\omega = j(t, z)\,dt\)) in~\eqref{eq:cold-integral} yields \(\int f\,d\nu_{\mathrm{cold}} = \int_0^1 f(\omega) g(\omega)\,d\omega\) with
\begin{equation}\label{eq:g-formula}
  g(\omega) = \sigma_0 \int_{\mathcal{P}(Y)^2} \frac{v(r(\omega, z), z)}{j(r(\omega, z), z)}\,\ee^{\Psi(r(\omega, z), z)}\,dm(z).
\end{equation}
Clearly \(g : \R \to (0,\infty)\) is globally continuous and strictly positive, and at \(\omega = 0\) we have \(r(0, z) = 0\), \(v(0, z)/j(0, z) = 1\), and \(\Psi(0, z) = 0\), so \(g(0) = \sigma_0\). Multiplying an arbitrary bounded continuous test by the ramp \(\max(0, \min(1, k(1 - \omega)))\) and sending \(k \to \infty\) identifies the restricted measure on \((-\infty, 1)\) completely.

\begin{theorem}[Continuous cold low-frequency density]\label{thm:cold-density}
There exists a unique cold half-measure \(\nu_{\mathrm{cold}}\) (independent of \(\mu \in (1/2, 2/3)\)) and a globally continuous strictly positive function \(g : \R \to (0, \infty)\) such that
\begin{equation}\label{eq:low-density}
  \nu_{\mathrm{cold}}\big\vert_{(-\infty, 1)} = g(\omega)\,\mathbf{1}_{(0, 1)}(\omega)\,d\omega,
  \qquad
  g(0) = \sigma_0 = \frac{\pi}{2}\bigl[G(1/2)G(3/2)\bigr]^4 > 0.
\end{equation}
In particular, \(D(\nu_{\mathrm{cold}}) = 0\), the real-axis boundary value satisfies \(\lim_{\eta \downarrow 0} A_{\nu_{\mathrm{cold}}}(\omega, \eta) = g(\omega)\) at every \(\omega \in (0, 1)\), and both zero-temperature DC limits~\eqref{eq:order-I} and~\eqref{eq:order-II} exist and equal \(\sigma_0\).
\end{theorem}

\begin{proof}
Equation~\eqref{eq:low-density} follows from~\eqref{eq:g-formula}, and immediately forces \(\nu_{\mathrm{cold}}(\{0\}) = 0\), so \(D(\nu_{\mathrm{cold}}) = 0\). By the fundamental theorem of calculus, \(\Omega^{-1}\nu_{\mathrm{cold}}((0,\Omega]) = \Omega^{-1}\int_0^\Omega g(\omega)\,d\omega \to g(0) = \sigma_0\) as \(\Omega \downarrow 0\), proving~\eqref{eq:order-I}. For any fixed \(\omega \in (0, 1)\), splitting the integral~\eqref{eq:intro-obs} into the reflected kernel \(\int P_\eta(\omega + x)\,d\nu_{\mathrm{cold}}(x) \le \eta\nu_{\mathrm{cold}}(\R)/(\pi\omega^2) \to 0\), the high-energy tail \(\int_{[1,\infty)} P_\eta(\omega - x)\,d\nu_{\mathrm{cold}}(x) \le \eta\nu_{\mathrm{cold}}(\R)/[\pi(1 - \omega)^2] \to 0\), and the low-frequency piece \(\int_{\R} \mathbf{1}_{(0,1)}(\omega + \eta y) g(\omega + \eta y)[\pi(1 + y^2)]^{-1}\,dy \to g(\omega)\) (by boundedness of \(g\) on \([0,1]\) and dominated convergence) proves \(\lim_{\eta \downarrow 0} A_{\nu_{\mathrm{cold}}}(\omega,\eta) = g(\omega)\) for every \(\omega \in (0,1)\). Letting \(\omega \downarrow 0\) yields \(g(\omega) \to g(0) = \sigma_0\), proving~\eqref{eq:order-II}.
\end{proof}

\subsection{Noncommuting thermal limits}\label{subsec:dens-counter}

Combining Theorems~\ref{thm:M-thermal},~\ref{thm:M-cooling},~\ref{thm:M-amplitude}, and~\ref{thm:cold-density} produces the complete microscopic counterexample, illustrated quantitatively and structurally in Figure~\ref{fig:limits}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (8.55,5.85);

  \draw[coldink!80,densely dotted,line width=0.85pt] (1.15,5.143) -- (8.55,5.143);
  \draw[hotink!80,densely dotted,line width=0.85pt] (1.15,2.065) -- (8.55,2.065);

  \draw[coldink,line width=1.15pt]
    (1.520,5.064) -- (1.890,5.121) -- (2.260,5.133) -- (2.630,5.137) --
    (3.000,5.140) -- (3.370,5.141) -- (3.740,5.141) -- (4.110,5.142) --
    (4.480,5.142) -- (4.850,5.142) -- (5.590,5.143) -- (6.330,5.143) --
    (7.070,5.143) -- (7.810,5.143) -- (8.550,5.143);
  \foreach \kx/\ky in {
    1.520/5.064, 1.890/5.121, 2.260/5.133, 2.630/5.137, 3.000/5.140,
    3.740/5.141, 4.850/5.142, 6.330/5.143, 7.810/5.143} {
    \fill[coldink] (\kx,\ky) circle (1.75pt);
  }

  \draw[accentred,densely dashed,line width=1.15pt]
    (1.520,1.421) -- (1.890,1.716) -- (2.260,1.826) -- (2.630,1.884) --
    (3.000,1.919) -- (3.370,1.943) -- (3.740,1.960) -- (4.110,1.973) --
    (4.480,1.983) -- (4.850,1.991) -- (5.590,2.003) -- (6.330,2.012) --
    (7.070,2.018) -- (7.810,2.024) -- (8.550,2.028);
  \foreach \kx/\ky in {
    1.520/1.421, 1.890/1.716, 2.260/1.826, 2.630/1.884, 3.000/1.919,
    3.740/1.960, 4.850/1.991, 6.330/2.012, 7.810/2.024} {
    \draw[accentred,fill=white,line width=0.8pt] (\kx-0.055,\ky-0.055) rectangle (\kx+0.055,\ky+0.055);
  }

  \node[anchor=north east,font=\scriptsize,text=coldink] at (8.44,4.98)
    {\(\mathcal{A} = G(\tfrac{1}{2})G(\tfrac{3}{2}) \approx 0.6450\)};
  \node[anchor=south east,font=\scriptsize,text=hotink] at (8.44,2.14)
    {\(1/\pi \approx 0.3183\)};

  \draw[coldink,line width=1.15pt] (2.25,4.12) -- (2.82,4.12);
  \fill[coldink] (2.535,4.12) circle (1.75pt);
  \node[anchor=west,font=\scriptsize] at (2.92,4.12)
    {\(L^{1/4} D_L^{\mathrm{C}} \to \mathcal{A}\) (Cauchy--Barnes factor)};

  \draw[accentred,densely dashed,line width=1.15pt] (2.25,3.52) -- (2.82,3.52);
  \draw[accentred,fill=white,line width=0.8pt] (2.48,3.465) rectangle (2.59,3.575);
  \node[anchor=west,font=\scriptsize] at (2.92,3.52)
    {\(n b_n^2 \to 1/\pi\) (Wallis partition norm)};

  \node[anchor=west,font=\scriptsize,text=subgray] at (2.25,2.92)
    {\(\sigma_0 = \frac{\pi}{4}(2\pi \mathcal{A}^4)(\tfrac{1}{\pi}) = \frac{\pi}{2}\mathcal{A}^4 \approx 0.2719\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.23,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (8.55,5.85);

\foreach \tx/\tl in {1.15/0, 3.00/5, 4.85/10, 6.70/15, 8.55/20} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\tl\)};
}
\foreach \tx in {2.075, 3.925, 5.775, 7.625} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.78);
}
\node[font=\footnotesize] at (4.85,0.22) {Finite size \(L\) or partition level \(n\)};

\foreach \ty/\tl in {0.950/0.2, 1.892/0.3, 2.835/0.4, 3.777/0.5, 4.719/0.6, 5.662/0.7} {
  \draw[black,line width=0.6pt] (1.15,\ty) -- (1.28,\ty);
  \draw[black,line width=0.6pt] (8.55,\ty) -- (8.42,\ty);
  \node[left=2pt,font=\scriptsize] at (1.15,\ty) {\(\tl\)};
}
\node[rotate=90,font=\footnotesize] at (0.34,3.40) {Normalized amplitude};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.98,5.86) {(b)};

\begin{scope}[shift={(9.95,1.35)}]
  \fill[coldfill!55] (0,0) rectangle (0.34,3.55);

  \draw[black,line width=0.8pt,->] (0,0) -- (3.85,0) node[right=2pt,font=\scriptsize] {\(T = \beta^{-1}\)};
  \draw[black,line width=0.8pt,->] (0,0) -- (0,3.90) node[left=2pt,font=\scriptsize] {\(\Omega\)};

  \fill[black] (2.82,3.05) circle (2.2pt);
  \node[anchor=south,font=\scriptsize] at (2.82,3.14) {\(b_{\nu_\beta}(\Omega)\)};

  \draw[coldink,line width=1.4pt,->] (2.74,3.05) -- (0.14,3.05);
  \node[anchor=south,font=\scriptsize,text=coldink] at (1.44,3.12)
    {\(T \downarrow 0\) first};
  \fill[coldink] (0,3.05) circle (2.2pt);
  \draw[coldink,line width=1.4pt,->] (0,2.97) -- (0,0.22);
  \node[anchor=east,font=\scriptsize,text=coldink,align=right] at (-0.10,1.65)
    {\(\Omega \downarrow 0\)\\[-1pt]\(\to \sigma_0\)};

  \draw[accentred,densely dashed,line width=1.35pt,->] (2.82,2.97) -- (2.82,0.14);
  \node[anchor=west,font=\scriptsize,text=hotink,align=left] at (2.92,1.72)
    {\(\Omega \downarrow 0\)\\[-1pt]\(\to 0\)};
  \draw[accentred,fill=white,line width=0.9pt] (2.82,0) circle (2.2pt);
  \draw[accentred,densely dashed,line width=1.35pt,->] (2.72,0) -- (0.20,0);
  \node[anchor=north,font=\scriptsize,text=hotink] at (1.46,-0.14)
    {\(T \downarrow 0\) second \(\to 0\)};

  \fill[coldink] (0,0.08) circle (1.9pt);
  \draw[accentred,fill=white,line width=0.85pt] (0.08,0) circle (1.9pt);
  \node[anchor=north east,font=\scriptsize] at (-0.06,-0.04) {\(0\)};

  \node[anchor=center,font=\fontsize{6.6pt}{7.8pt}\selectfont,text=subgray,align=center] at (1.48,1.65)
    {Fixed \(T > 0\):\\[-1pt]no real-axis DC\\[-1pt](dense poles)};
\end{scope}
\end{tikzpicture}
\caption{Quantitative normalization and noncommuting limit geometry for the periodic two-dimensional dimer model. (a) Exact finite-size values of the rescaled flat Cauchy product \(L^{1/4} D_L^{\mathrm{C}}\) (filled blue circles, solid curve; Theorem~\ref{thm:M-amplitude}) converging rapidly to \(\mathcal{A} = G(1/2)G(3/2) \approx 0.6450\) and of the Wallis partition normalization \(n b_n^2\) (open red squares, dashed curve) converging to \(1/\pi \approx 0.3183\); together with \(L p_L^4 \to 2\pi\mathcal{A}^4\) they fix \(\sigma_0 = \frac{\pi}{2}\mathcal{A}^4 \approx 0.2719\). (b) Noncommuting limit paths in the \((T, \Omega)\) plane (\(T = \beta^{-1}\)) for every \(\mu \in (1/2, 2/3)\) and every selection \(\nu_\beta\): taking \(T \downarrow 0\) first at fixed \(\Omega \in (0,1)\) reaches \(b_{\nu_{\mathrm{cold}}}(\Omega)\) and sending \(\Omega \downarrow 0\) yields \(\sigma_0 > 0\) (solid blue path, matching the zero-temperature real-axis DC limit~\eqref{eq:order-II}), whereas shrinking the frequency window \(\Omega \downarrow 0\) first at fixed \(T > 0\) yields \(0\) and then taking \(T \downarrow 0\) remains \(0\) (dashed red path). Throughout \(T > 0\), dense atomic poles in \((0,1)\) prevent any finite real-axis DC limit.}
\label{fig:limits}
\end{figure}

\begin{theorem}[Noncommuting optical limits in the dimer model]\label{thm:M-counterexample}
There exist constants \(\mathcal{A} = G(1/2)G(3/2) > 0\) and \(\sigma_0 = \frac{\pi}{2}\mathcal{A}^4 > 0\), a unique cold optical half-measure \(\nu_{\mathrm{cold}}\), and a globally continuous strictly positive function \(g : \R \to (0,\infty)\) satisfying~\eqref{eq:low-density} with \(D(\nu_{\mathrm{cold}}) = 0\), \(\lim_{\eta\downarrow 0} A_{\nu_{\mathrm{cold}}}(\omega,\eta) = g(\omega)\) for all \(\omega \in (0,1)\), and both zero-temperature DC limits~\eqref{eq:order-I} and~\eqref{eq:order-II} equal to \(\sigma_0\), such that for \emph{every} chemical potential \(\mu \in (1/2, 2/3)\):
\begin{enumerate}
  \item \emph{Joint cooling:} \(\nu_{\beta,L} \to \nu_{\mathrm{cold}}\) weakly as \((\beta, L) \to (\infty,\infty)\) at arbitrary relative rates.
  \item \emph{Dense thermal poles and failure of positive-temperature real-axis DC:} Fixed-temperature bulk selections exist, and the common countable positive-temperature atom set \(C_\mu \subset (0,\infty)\) of Theorem~\ref{thm:M-thermal} is \emph{dense in \((0,1)\)}: every nonempty open subinterval \((a, b) \subseteq (0, 1)\) contains a point of \(C_\mu\). Consequently, at every fixed \(\beta > 0\) and for every weak bulk accumulation point \(\rho\) of \(\{\nu_{\beta,L}\}\), \(\rho\) satisfies~\eqref{eq:hot-atoms}--\eqref{eq:hot-ae} and admits \emph{no} finite real-axis DC limit \(v \in \R\). In particular, order~\eqref{eq:order-III} fails for every \(v \in \R\) (both along arbitrary selections \(\beta \mapsto \nu_\beta\) and under the stricter requirement that the fixed-\(\beta\) volume limit exist).
  \item \emph{Noncommuting \(T \to 0\) and \(\Omega \downarrow 0\) window limits:} For every selection \(\beta \mapsto \nu_\beta\) of fixed-temperature bulk accumulation points, \(\nu_\beta \to \nu_{\mathrm{cold}}\) weakly as \(\beta \to \infty\), \(\lim_{\beta \to \infty} b_{\nu_\beta}(\Omega) = b_{\nu_{\mathrm{cold}}}(\Omega)\) for every \(\Omega \in (0, 1)\), and the two reversed frequency-window limits exist uniquely with distinct values:
  \begin{equation}\label{eq:noncommuting}
    \lim_{\beta \to \infty} \lim_{\Omega \downarrow 0} b_{\nu_\beta}(\Omega) = 0,
    \qquad
    \lim_{\Omega \downarrow 0} \lim_{\beta \to \infty} b_{\nu_\beta}(\Omega) = \sigma_0 > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Take \(\mathcal{A} = G(1/2)G(3/2)\) from Theorem~\ref{thm:M-amplitude}, evaluate \(\nu_{\mathrm{cold}}\) and \(g\) from the \(\mu\)-independent reference sequence \(\nu_L^{\mathrm{ref}}\) via Theorem~\ref{thm:cold-density}, and match each \(\mu \in (1/2, 2/3)\) to the same \(\nu_{\mathrm{cold}}\) by~\eqref{eq:moment-conv} and Theorem~\ref{thm:M-cooling}.

To prove density of \(C_\mu\) in \((0, 1)\), fix any \(0 < a < b \le 1\) and choose any selection \(\beta \mapsto \nu_\beta\) (which exists by Theorem~\ref{thm:M-thermal}(1)). Because \(g\) is continuous and strictly positive on \((0, 1)\), Theorem~\ref{thm:cold-density} gives \(\nu_{\mathrm{cold}}((a, b)) = \int_a^b g(\omega)\,d\omega > 0\). Since \(\nu_\beta \to \nu_{\mathrm{cold}}\) weakly, Portmanteau lower semicontinuity on the open interval \((a, b)\) yields \(\liminf_{\beta \to \infty} \nu_\beta((a, b)) \ge \nu_{\mathrm{cold}}((a, b)) > 0\); in particular, \(\nu_\beta((a, b)) > 0\) for some \(\beta > 0\). Because \(\nu_\beta(C_\mu^c) = 0\) by Theorem~\ref{thm:M-thermal}(2), the interval \((a, b)\) cannot lie in \(C_\mu^c\), so \((a, b) \cap C_\mu \ne \varnothing\).

Since \(C_\mu\) is dense in \((0, 1)\) and every \(x \in C_\mu\) satisfies \(A_\rho(x, \eta) \to +\infty\) by~\eqref{eq:hot-atoms}, every right neighborhood \((0, \delta)\) contains a pole of \(A_\rho\), refuting any finite real-axis DC limit at every \(\beta > 0\) and every bulk accumulation point \(\rho\), and therefore refuting~\eqref{eq:order-III} for all \(v \in \R\).

Finally, for any selection \(\beta \mapsto \nu_\beta\), equation~\eqref{eq:hot-ir} gives \(\lim_{\Omega \downarrow 0} b_{\nu_\beta}(\Omega) = 0\) at every \(\beta > 0\), proving the first identity of~\eqref{eq:noncommuting}. Conversely, for every fixed \(\Omega \in (0, 1)\), Theorem~\ref{thm:cold-density} shows that \(\nu_{\mathrm{cold}}(\{0\}) = \nu_{\mathrm{cold}}(\{\Omega\}) = 0\), so the half-open interval \((0, \Omega]\) is a continuity set of \(\nu_{\mathrm{cold}}\). Weak convergence \(\nu_\beta \to \nu_{\mathrm{cold}}\) therefore implies \(\nu_\beta((0, \Omega]) \to \nu_{\mathrm{cold}}((0, \Omega])\) and hence \(b_{\nu_\beta}(\Omega) \to b_{\nu_{\mathrm{cold}}}(\Omega)\) as \(\beta \to \infty\). Letting \(\Omega \downarrow 0\) yields \(\sigma_0\) by Theorem~\ref{thm:cold-density}, establishing the second identity of~\eqref{eq:noncommuting}.
\end{proof}

\section{Discussion}\label{sec:discussion}

The two pillars proved in Sections~\ref{sec:islands}--\ref{sec:density} clarify a sharp structural divide in the theory of two-dimensional quantum transport and optical conductivity.

\subsection{Thermal fragility of zero-temperature continuity}\label{subsec:disc-mechanism}

In linear-response discussions of metallic or anomalous-metallic phases in two dimensions~\cite{swz1993,damle1997,kapitulnik2019,phillips2003}, it is tempting to infer finite-temperature dissipative transport from a continuous, strictly positive low-frequency optical conductivity at \(T = 0\), or conversely to extract a DC conductivity from a Lebesgue almost-everywhere boundary value (and, in numerical studies such as quantum Monte Carlo analyses of two-dimensional lattice bosons~\cite{smakov2005}, analogous extrapolations are frequently attempted from Matsubara-frequency data). Theorems~\ref{thm:islands} and~\ref{thm:M-counterexample} demonstrate rigorously why neither the zero-temperature continuity inference nor the almost-everywhere boundary-value inference holds without further physical structure, underscoring why real-axis positive-temperature transport cannot be taken for granted from broadened or indirect proxies.

First, Theorem~\ref{thm:islands} identifies a broad class of two-dimensional lattice models, specifically any local model whose conserved finite-valued static labels allow finite open boxes to be decoupled for arbitrary site-dependent Peierls phases, in which the finite-temperature bulk optical spectrum is rigidly anchored to its finite-box atomic lines. Every bright finite-box transition survives at strictly positive density in the full grand-canonical Gibbs trace, regardless of how complicated the exterior background may be. As a result, a continuous low-frequency background can never shield the real frequency axis from either opening a hard gap above zero or accumulating divergent Lorentzian poles arbitrarily close to zero.

Second, the periodic dimer model~\eqref{eq:M-H} shows that this finite-temperature atomic collapse can coexist with the strongest conceivable zero-temperature low-frequency optical continuity. Every individual edge conserves its own total charge \(k_e\), so charge can oscillate across an edge without ever transporting macroscopically across the torus (indeed \(\Upsilon = 0\) identically, and \(D = 0\) both at every \(\beta > 0\) and in the cold limit). At any fixed positive temperature, thermally excited bad edges occur with strictly positive density, so good-run probabilities satisfy an exponential upper bound \(q(\beta)^\ell\) and uncut rows give a vanishing contribution in the thermodynamic limit. Because each segment has finite Hilbert space and bounded polarization \(\norm{\Pi_\ell} \le \ell\), its inverse-square optical moment grows only as \(O(\beta \ell^2)\), enforcing both pure-point concentration on \(C_\mu\) and faster-than-quadratic infrared depletion \(\nu_\beta((0,\Omega]) = o_\beta(\Omega^2)\).

When the system is cooled (\(\beta \to \infty\)), the finite-size probability of finding an entire defect-free row of length \(L\) can still vanish if \(L\) grows rapidly relative to \(\beta\). Nevertheless, the \emph{density} of bad edges vanishes as \(O(\beta^{-1})\) and the density of Majorana excitations vanishes uniformly across all joint limits \((\beta, L) \to (\infty,\infty)\). Because every even optical moment is a spatial average of local nested commutators, the optical half-measure converges weakly to that of four critical transverse-field Ising chains~\cite{lsm1961,pfeuty1970}. The flat Cauchy determinant~\eqref{eq:flat-wallis} reproduces the classical critical Ising spin-correlation amplitude \(\mathcal{A} = G(1/2)G(3/2)\)~\cite{pfeuty1970,barnes1900,deift2013,wmtb1976}, and the finite-volume overlap assembly yields the optical coefficient \(\sigma_0 = \frac{\pi}{2}\mathcal{A}^4 > 0\). The resulting zero-temperature density \(g(\omega)\) is strictly positive and continuous on \((0,1)\) with right limit \(\sigma_0\), and weak convergence itself forces the temperature-independent positive-temperature poles \(C_\mu\) to be dense throughout \((0,1)\).

\subsection{Finite-resolution probes}\label{subsec:disc-exp}

From a theoretical and numerical standpoint, Theorem~\ref{thm:M-counterexample} sounds a concrete caution for numerical analytic continuation and finite-size Kubo diagnostics~\cite{rigol2008,bertini2021}. At any fixed positive temperature, the exact real-axis boundary value of the periodic dimer model vanishes for Lebesgue-almost every \(\omega\), while diverging to \(+\infty\) on the countable set \(C_\mu \subset (0,\infty)\), whose intersection with \((0,1)\) is dense in \((0,1)\). Meanwhile, at any fixed positive broadening \(\eta > 0\), weak convergence \(\nu_\beta \to \nu_{\mathrm{cold}}\) passes through the smooth bounded kernel \(P_\eta(\omega \pm x)\), so the finite-width spectra \(A_{\nu_\beta}(\omega, \eta)\) converge upon cooling to the broadened cold spectrum \(A_{\nu_{\mathrm{cold}}}(\omega, \eta)\), and for every fixed \(\omega \in (0, 1)\), subsequently sending \(\eta \downarrow 0\) recovers \(g(\omega)\) (and then \(\omega \downarrow 0\) recovers \(\sigma_0\)). Among the four iterated limits compared in Table~\ref{tab:orders}, removing the broadening \(\eta \downarrow 0\) at fixed positive temperature exposes the dense forest of atomic poles and destroys the real-axis DC limit, whereas shrinking the frequency window \(\Omega \downarrow 0\) before cooling yields \(0\) through the infrared depletion \(\nu_\beta((0,\Omega]) = o_\beta(\Omega^2)\) instead of the cooling-first limit \(\sigma_0\) (joint trajectories \((\beta_n, \Omega_n) \to (\infty, 0)\) can likewise yield \(0\) if \(\Omega_n\) shrinks rapidly enough relative to \(\beta_n\)).

Programmable Rydberg-atom arrays have realized constrained dimer-like degrees of freedom~\cite{semeghini2021}, while ultracold atoms in optical lattices provide a versatile platform for quantum many-body simulation~\cite{bloch2008}. Periodic phase modulation has been proposed as a spectroscopic probe of current correlations and optical conductivity~\cite{tokuno2011}, and frequency-resolved conductivity spectra have been measured in an optical lattice via oscillatory displacements of the trapping potential~\cite{anderson2019}. Our results show that a strictly positive low-frequency absorption inferred from finite-resolution low-temperature measurements (here modeled by the idealized sharp frequency window \(b_\nu(\Omega)\)) can coexist with the absence of a finite real-axis DC conductivity at every positive temperature, even for purely intra-edge charge oscillations with zero static stiffness.

\subsection{Open problems}\label{subsec:disc-open}

Several sharp mathematical questions remain open:
\begin{enumerate}
  \item \emph{Breaking the static-label obstruction:} In the periodic dimer model~\eqref{eq:M-H}, every edge charge \(k_e\) is strictly conserved. Does adding a small inter-edge charge-transferring hopping perturbation destroy the static-label fragmentation and restore a continuous, strictly positive real-axis DC conductivity at positive temperature, or does localization persist?
  \item \emph{Uniqueness of fixed-temperature bulk limits:} Theorems~\ref{thm:M-thermal} and~\ref{thm:M-counterexample} intentionally avoid assuming that the fixed-\(\beta\) volume limit \(\lim_{L\to\infty}\nu_{\beta,L}\) is unique, working instead with arbitrary selections of weak bulk accumulation points. Formalizing uniqueness of the fixed-temperature single-row optical limit (which can be approached via one-dimensional transfer operators) and determining the fixed-temperature Gibbs phase structure of the independent classical vertex sector \(K_{\mathrm{d}}\) lie outside the present work.
  \item \emph{Single-boundary-sector pole density:} Theorem~\ref{thm:M-counterexample} proves density of the union \(C_\mu\) over all \(256\) pairs of frozen endpoint spins \((s_L, s_R)\) by combining weak cooling convergence with positivity of \(g\). Whether the bright transition energies of a single fixed boundary-spin pair \((s_L, s_R)\) already form a dense subset of \((0,1)\) is not decided by the present proof.
  \item \emph{High-frequency behavior and parameters outside \((1/2, 2/3)\):} Theorem~\ref{thm:cold-density} identifies the zero-temperature optical measure below the cutoff \(\omega = 1\) and for \(\mu \in (1/2, 2/3)\). Determining the full cold spectral density above \(\omega = 1\) and characterizing the phase boundaries at \(\mu = 1/2\) and \(\mu = 2/3\) remain open.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All fifteen formal targets underlying the theorems, propositions, and lemma of Sections~\ref{sec:islands}--\ref{sec:density} have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 Lake package \code{bm-thermal-limits-lean} (revision \code{3b3e8a7}, publicly available at \url{https://github.com/takkyu2/bm-thermal-limits-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25695975}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point simulation, random sampling, or external solver enters any proof. Every comparison target depends exclusively on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Theorem concordance}\label{subsec:app-concordance}

The standalone repository contains 182 tracked files totaling 875,666 bytes (0.84~MiB), including 153 Lean source files (15,654 physical lines): \code{Challenge.lean} (678 lines, 30,943 bytes), \code{Solution.lean} (153 lines, 8,255 bytes), \code{Axioms.lean} (178 lines), and 150 proof modules in \code{Thermal/}. Every Lean source file starts with \code{module} and lies far below the 10,000-line per-file limit (maximum 678 lines).

The independent specification \code{Challenge.lean} imports only \code{Mathlib}, shares its public definition preamble verbatim with \code{Thermal/Statement.lean}, and declares all fifteen comparison targets in the \code{Thermal} namespace via fifteen \code{private axiom spec_*} slots passed directly to public theorems of matching types. The proof entry point \code{Solution.lean} imports \code{Thermal.Counterexample} without importing \code{Challenge.lean}, proves all fifteen targets with zero \code{sorry} placeholders, and contains none of the \code{spec_*} declarations. Table~\ref{tab:concordance} maps all fifteen comparison targets in \code{comparator.json} order to the numbered statements in Sections~\ref{sec:islands}--\ref{sec:density}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the fifteen comparison targets in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{Thermal}, in \code{comparator.json} order) and the results of this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Thermal.*}) & Paper result & Statement summary \\
\midrule
1 & \code{bright} & Lemma~\ref{lem:bright} & Lehmann transition weight \(w_\beta(a,b;j) > 0 \iff j \ne 0\) for \(\beta > 0\), \(a < b\) \\
2 & \code{thermal_patch} & Prop.~\ref{prop:patch} & Full-Gibbs patch insertion bound with cost \(\abs{A}^{\abs{T}} \ee^{2\beta\abs{T}r^2}\) and exterior weight \(g\) \\
3 & \code{packed_line} & Prop.~\ref{prop:packed} & Area-normalized line intensity lower bound across arbitrary disjoint embedded copies controlled by triggering patch embeddings \\
4 & \code{contact_rule} & Prop.~\ref{prop:contact} & Uniform Peierls current \(J(\mathbf{1}) = \ii[\diag(E), X]\) and finite \(f\)-sum rule \\
5 & \code{optical_bulk} & Thm.~\ref{thm:islands}(1) & Existence of weak bulk accumulation points for open squares prior to isolation \\
6 & \code{theorem_islands} & Thm.~\ref{thm:islands}(1)--(3), under isolation & Existence of weak bulk accumulation points, positive atom retention, \(\supp(\mu)\cap(0,\infty) = \overline{S_\beta}\cap(0,\infty)\), gap-or-poles dichotomy, no positive real-axis DC \\
7 & \code{M_edges} & Thm.~\ref{thm:M-edges} & Bijection to all 32 physical edge states, charge, order parameter \(X_1\), and good-edge flips \\
8 & \code{M_twist} & Thm.~\ref{thm:M-twist} & Phase invariance of total free energy (\(\beta \in \R\) via totalized division), \(\Upsilon = 0\), Hermiticity, and exact first/second Peierls derivatives \\
9 & \code{M_volume} & Prop.~\ref{prop:M-volume}, \eqref{eq:M-volume} & Reduction of full \(L \times L\) torus optical measure to a single row divided by \(L\) \\
10 & \code{M_thermal} & Thm.~\ref{thm:M-thermal} & Bulk selections and common countable \(C_\mu\): positive atoms/poles, \(D = 0\), \(\int E^{-2}\,d\nu < \infty\), \(o_\beta(\Omega^2)\), a.e.\ zero boundary \\
11 & \code{M_cooling} & Thm.~\ref{thm:M-cooling} & Unique joint weak limit as \((\beta, L) \to (\infty,\infty)\) and convergence of every thermal selection \\
12 & \code{M_polarization} & Prop.~\ref{prop:M-volume}, \eqref{eq:M-polar} & Unprojected torus positive-frequency polarization formula \\
13 & \code{M_fragment} & Prop.~\ref{prop:M-fragment} & Contact identity \([\Pi_a, [H, \Pi_a]] = F_a\), \(\int E^{-2}\,d\nu \le \pi\beta L^2\), and \(\nu(\R) \le 2\pi L\) for all \(L \in \Nat\) \\
14 & \code{M_amplitude} & Thm.~\ref{thm:M-amplitude} & Convergence of canonical Barnes log series at \(\abs{z} = 1/2\) and \(L^{1/4} D_L^{\mathrm{C}} \to G(1/2)G(3/2)\) \\
15 & \code{M_counterexample} & Thms.~\ref{thm:M-amplitude},~\ref{thm:cold-density},~\ref{thm:M-counterexample} & \(L^{1/4}D_L^{\mathrm{C}} \to \mathcal{A}\), \(\mu\)-independent \(\nu_{\mathrm{cold}}\), globally continuous \(g > 0\) with \(\nu_{\mathrm{cold}}\vert_{(-\infty,1)} = g(\omega)\mathbf{1}_{(0,1)}(\omega)\,d\omega\) and \(g(0) = \sigma_0\), \(D = 0\), dense \(C_\mu \cap (0,1)\), failure of~\eqref{eq:order-III}, reversed window limits \(0\) vs.\ \(\sigma_0\) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Module map}\label{subsec:app-modules}

To keep Sections~\ref{sec:intro}--\ref{sec:discussion} free of code identifiers, Tables~\ref{tab:module-map-a} and~\ref{tab:module-map-b} map every definition family and proof stage in the main text to the 150 Lean modules under \code{Thermal/}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section Lean module map across \code{Thermal/} in \code{bm-thermal-limits-lean} (Part~I: Sections~\ref{sec:intro}--\ref{sec:cooling}, covering the specification preamble, isolated finite regions, periodic dimer thermal spectrum, and joint cooling limit).}
\label{tab:module-map-a}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and key declarations \\
\midrule
\S\ref{sec:intro}--\S\ref{sec:islands} & Shared specification preamble and isolated finite regions (17 modules) & \code{Thermal/Statement.lean} (preamble matching \code{Challenge.lean}: \code{Op}, \code{strength}, \code{coeff}, \code{Z}, \code{raw}, \code{response}, \code{Probe}, \code{Splits}, \code{Words}, \code{LocalBox}, \code{cost}, \code{Spectrum}, \code{Bulk}, \code{Drude}, \code{band}, \code{absorb}, \code{Boundary}, \code{PointDC}, \code{Gap}, \code{Accumulating}, \code{Rect}, \code{Cells}, \code{Plane}, \code{Islands}, \code{active}, \code{boxes}, \code{IslandResult}); \code{Thermal/Spectral.lean}, \code{Thermal/Words.lean}, \code{Thermal/Gibbs.lean}, \code{Thermal/Product.lean}, \code{Thermal/Moment.lean}, \code{Thermal/Patch.lean}, \code{Thermal/Split.lean}, \code{Thermal/Bounds.lean}, \code{Thermal/Insert.lean}, \code{Thermal/Copies.lean}, \code{Thermal/Grid.lean}, \code{Thermal/SumRule.lean}, \code{Thermal/Mass.lean}, \code{Thermal/Tight.lean}, \code{Thermal/Poisson.lean}, \code{Thermal/Islands.lean} \\
\S\ref{sec:thermal} & Periodic dimer torus, row cutting, fragment domination, and a.e.\ boundary (30 additional modules plus shared preamble) & \code{Thermal/Statement.lean} (\code{Table}, \code{modes}, \code{physical}, \code{ringH}, \code{ringP}, \code{twist}, \code{vertices}, \code{torusM}, \code{opticalM}, \code{InWindow}, \code{staticFree}, \code{stiffness}, \code{ThermalSelection}, \code{Hot}, \code{polarizationSum}); \code{Thermal/Basic.lean}, \code{Thermal/Edge.lean}, \code{Thermal/Frame.lean}, \code{Thermal/Law.lean}, \code{Thermal/Trace.lean}, \code{Thermal/FiniteOpt.lean}, \code{Thermal/Rearrange.lean}, \code{Thermal/Inverse.lean}, \code{Thermal/Phase.lean}, \code{Thermal/Hold.lean}, \code{Thermal/Mixture.lean}, \code{Thermal/RowBounds.lean}, \code{Thermal/Force.lean}, \code{Thermal/Cyclic.lean}, \code{Thermal/Glue.lean}, \code{Thermal/Fragment.lean}, \code{Thermal/Boundary.lean}, \code{Thermal/Readout.lean}, \code{Thermal/Pieces.lean}, \code{Thermal/Stage.lean}, \code{Thermal/SegmentBound.lean}, \code{Thermal/Polarization.lean}, \code{Thermal/HotUpper.lean}, \code{Thermal/HotTight.lean}, \code{Thermal/Pattern.lean}, \code{Thermal/Lights.lean}, \code{Thermal/Little.lean}, \code{Thermal/Dyadic.lean}, \code{Thermal/AlmostEvery.lean}, \code{Thermal/Thermal.lean} \\
\S\ref{sec:cooling} & Defect density, Majorana chains, nested commutators, and cooling (39 modules) & \code{Thermal/Ensemble.lean}, \code{Thermal/Ket.lean}, \code{Thermal/Entropy.lean}, \code{Thermal/Defect.lean}, \code{Thermal/Wire.lean}, \code{Thermal/Major.lean}, \code{Thermal/Wave.lean}, \code{Thermal/Mode.lean}, \code{Thermal/Ram.lean}, \code{Thermal/Inversion.lean}, \code{Thermal/Quad.lean}, \code{Thermal/Seam.lean}, \code{Thermal/Car.lean}, \code{Thermal/Vac.lean}, \code{Thermal/Line.lean}, \code{Thermal/Fock.lean}, \code{Thermal/Tensor.lean}, \code{Thermal/Strand.lean}, \code{Thermal/Occupy.lean}, \code{Thermal/Low.lean}, \code{Thermal/Front.lean}, \code{Thermal/Contract.lean}, \code{Thermal/Scene.lean}, \code{Thermal/Wick.lean}, \code{Thermal/Normal.lean}, \code{Thermal/Gate.lean}, \code{Thermal/Reach.lean}, \code{Thermal/Nest.lean}, \code{Thermal/LocalOp.lean}, \code{Thermal/OptLocal.lean}, \code{Thermal/Pave.lean}, \code{Thermal/ColdAvg.lean}, \code{Thermal/NestGap.lean}, \code{Thermal/GibbsMoment.lean}, \code{Thermal/Cap.lean}, \code{Thermal/Clip.lean}, \code{Thermal/Cosh.lean}, \code{Thermal/Mirror.lean}, \code{Thermal/Cooling.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section Lean module map across \code{Thermal/} in \code{bm-thermal-limits-lean} (Part~II: Sections~\ref{sec:determinant}--\ref{sec:density}, covering finite form factors, Barnes normalization, strict partitions, low-frequency density, and limit-order assembly).}
\label{tab:module-map-b}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and key declarations \\
\midrule
\S\ref{sec:determinant} & Reference seam, Cauchy determinants, Wallis ratios, and Barnes products (27 modules) & \code{Thermal/Parity.lean}, \code{Thermal/StateEnergy.lean}, \code{Thermal/ManyEnergy.lean}, \code{Thermal/RefMoment.lean}, \code{Thermal/VacGap.lean}, \code{Thermal/VacLight.lean}, \code{Thermal/RealVac.lean}, \code{Thermal/Move.lean}, \code{Thermal/MoveChi.lean}, \code{Thermal/Raising.lean}, \code{Thermal/Wedge.lean}, \code{Thermal/Overlap.lean}, \code{Thermal/Blades.lean}, \code{Thermal/Entries.lean}, \code{Thermal/CauchyDet.lean}, \code{Thermal/Chord.lean}, \code{Thermal/LogDet.lean}, \code{Thermal/Ratio.lean}, \code{Thermal/Single.lean}, \code{Thermal/Wallis.lean}, \code{Thermal/Flat.lean}, \code{Thermal/Barnes.lean}, \code{Thermal/Smooth.lean}, \code{Thermal/ShiftGrid.lean}, \code{Thermal/Curve.lean}, \code{Thermal/Factor.lean}, \code{Thermal/FactorBound.lean} \\
\S\ref{sec:density} & Four-color strict partitions, compact inversion, and limit-order assembly (37 modules) & \code{Thermal/Residue.lean}, \code{Thermal/Flow.lean}, \code{Thermal/Bias.lean}, \code{Thermal/PartWeight.lean}, \code{Thermal/PartBalance.lean}, \code{Thermal/Colored.lean}, \code{Thermal/BoxEdge.lean}, \code{Thermal/FlowSum.lean}, \code{Thermal/PartPower.lean}, \code{Thermal/PowerLimit.lean}, \code{Thermal/PolySpan.lean}, \code{Thermal/Marks.lean}, \code{Thermal/ShapeTests.lean}, \code{Thermal/ShapeLaw.lean}, \code{Thermal/Bare.lean}, \code{Thermal/Ends.lean}, \code{Thermal/Join.lean}, \code{Thermal/SoftCut.lean}, \code{Thermal/Placement.lean}, \code{Thermal/PartFactor.lean}, \code{Thermal/Speed.lean}, \code{Thermal/Derivative.lean}, \code{Thermal/PairKernel.lean}, \code{Thermal/Envelope.lean}, \code{Thermal/Bracket.lean}, \code{Thermal/Stairs.lean}, \code{Thermal/Profile.lean}, \code{Thermal/InverseScale.lean}, \code{Thermal/Jacobian.lean}, \code{Thermal/SwapInt.lean}, \code{Thermal/Ramp.lean}, \code{Thermal/LowRep.lean}, \code{Thermal/LineTest.lean}, \code{Thermal/RealBoundary.lean}, \code{Thermal/WeakBand.lean}, \code{Thermal/Orders.lean}, \code{Thermal/Counterexample.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record}\label{subsec:app-record}

Full mechanical verification was executed on an x86-64 Linux host (Lean~4.36.0, Mathlib~v4.36.0, Python~3.12.3, \code{bubblewrap}~0.12.0) on December~27, 2026:
\begin{itemize}
  \item \emph{Single-pass clean build and full audit (\code{scripts/verify.sh}, \code{VERIFY_JOBS=2}).} Exit status~\code{0} in 596~s wall time (601~s including pinned dependency setup; clean build of all 152 buildable modules in 376.87~s with 18,555 jobs and zero warnings; peak process-tree RSS 6.98~GiB). \code{Axioms.lean} checked all 15 public targets and 158 \texttt{\#print axioms} declarations, confirming exclusive dependence on \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.
  \item \emph{Dual-kernel Lake Comparator replay (\code{scripts/compare.sh}).} Exit status~\code{0} in 215.67~s inside \code{bubblewrap}. Both the independent external checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, 71,151 exported declarations accepted in 16.01~s) and Lean's default kernel (accepted in 134.09~s) verified the identical exported solution (\code{Your solution is okay!}).
  \item \emph{Independent replay of the isolation theorems (\code{scripts/verify-islands.sh}).} Extracting only the six isolation targets (\code{Thermal.bright} through \code{Thermal.theorem_islands}) and their 17 \code{Thermal/} modules into a disposable standalone directory containing none of the periodic dimer code passed clean build (53.85~s), 6-target axiom checks, and dual-kernel comparator replay (\code{con-ron} accepting 44,942 declarations in 8.01~s and Lean's default kernel accepting in 63.05~s; 196~s total).
  \item \emph{Exact combinatorial check and post-packaging integrity.} Outside Lean, the deterministic script \code{scripts/finite.py} exhaustively checks all 32 physical edge states (16 good, 16 frozen), all 64 good-edge logical flips with exact integer Peierls exponents, and all bad--good bond energies \(\{-3,-1,1,3\}\). Standalone packaging edited only docstring comments in three Lean files (\code{Challenge.lean}, \code{Solution.lean}, and \code{Thermal/Statement.lean}) to remove internal draft equation tags, leaving 100\% of non-comment Lean code across all 153 files byte-for-byte identical (invariant non-comment Lean SHA-256 prefix \code{7750b8d75794}; current Lean SHA-256 prefix \code{5dac0de1d042}; inputs SHA-256 prefix \code{ddbb48ffd382} across 171 inputs). Both \code{scripts/check.py --manifest} and the \code{PalomarSubmission} static validation suite (\code{e6254aed}) passed on the packaged tree.
\end{itemize}
No external registry acceptance or third-party peer review is claimed, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}